%% file: main.tex
\documentclass[reqno]{amsart}
\input{preamble}
\begin{document}

\title[A simple instability test for Bernoulli cones]{A simple instability test for one-phase Bernoulli cones\\ in dimensions five and six}
\author{Zhonggan Huang}
\dedicatory{This work was carried out through human interaction with ChatGPT~6.3~Astra and several earlier versions of ChatGPT.}
\address{Institute for Theoretical Sciences, Westlake University, Hangzhou 310030, China}
\email{huangzhonggan@westlake.edu.cn}
\date{\today}

\begin{abstract}
We prove that every smooth nonflat one-phase Bernoulli cone~$u$ in dimension five or six is unstable. We use the positive test function
\begin{equation*}
 v=\left(|D^2u|^2+
       \left(\frac{1-|Du|^2}{2u}\right)^2\right)^{1/3}
 \qquad\text{on }\mathbb{S}^{d-1}\cap\{u>0\}.
\end{equation*}
The quotient extends smoothly to the free boundary, where it equals the strictly positive mean curvature. This test simplifies the one used in OpenAI's proof of the critical dimension, released on October~6, 2026. Both~$v$ and the accompanying vector field are smooth on the closed spherical section. A pointwise calculation and the divergence theorem therefore suffice on the sphere, with no cutoff at Hessian zeros or suspension tips. Despite the simple form of the test, the algebraic verification is remarkably lengthy and requires computer assistance. The main computation is an exact polynomial identity and a positivity check for six matrix polynomials. We also give a weighted variant with a smaller polynomial identity and simpler matrix positivity checks.
\end{abstract}
\maketitle
\tableofcontents

\input{introduction}
\input{geometry}
\input{currents}
\input{positivity}
\input{products}
\input{averaging}
\input{consequences}
\appendix
\input{four}
\input{variation}
\input{verification}
\input{arithmetic}
% \bib, bibdiv, biblist are defined by the amsrefs package.

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}

\usepackage{hyperref}
\usepackage{tabularx} % Required for adjusting table width

\usepackage{varwidth}
\usepackage{enumitem}
\usepackage{subcaption}  % In the preamble

\usepackage{esint}
\usepackage{amssymb,centernot}
\usepackage{mathtools} % For \essinf
\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\usepackage{pgfplots}
\usepackage{amsmath,amsthm}

\pgfplotsset{compat=1.18}

\usepackage{graphicx}
\usepackage{amsrefs,enumitem,pgfkeys}
\usepackage{soul}
\usepackage{dirtytalk}
\usepackage{mathrsfs}
\usepackage{MnSymbol,wasysym}
\usepackage{fancyhdr}
\usepackage{time}

\usepackage[margin=1in]{geometry}
 
\newcommand\restr[2]{{% we make the whole thing an ordinary symbol
  \left.\kern-\nulldelimiterspace % automatically resize the bar with \right
  #1 % the function
  \vphantom{\big|} % pretend it's a little taller at normal size
  \right|_{#2} % this is the delimiter
  }}

\usepackage{comment}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{definition}[theorem]{Definition}

\newcommand{\eref}[1]{(\ref{e.#1})}
\newcommand{\tref}[1]{Theorem \ref{t.#1}}
\newcommand{\lref}[1]{Lemma \ref{l.#1}}
\newcommand{\pref}[1]{Proposition \ref{p.#1}}
\newcommand{\cref}[1]{Corollary \ref{c.#1}}

\newcommand{\sref}[1]{Section \ref{s.#1}}

\newcommand{\dref}[1]{Definition \ref{d.#1}}

\numberwithin{theorem}{section}
\numberwithin{equation}{section}

\newcommand{\loc}{\textup{loc}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Oa}{\mathcal{O}}

\newcommand{\grad}{\nabla}

\usepackage{mathtools}

\newcommand{\pt}{\partial}

\newcommand{\bca}{\begin{cases}}
\newcommand{\eca}{\end{cases}}

\newcommand{\lb}{\left(}

\newcommand{\rb}{\right)}

\newcommand{\Ha}{{\mathcal{H}}}

\newcommand{\Ra}{{\mathcal{R}}}
\newcommand{\Ea}{{\mathcal{E}}}

\newcommand{\La}{{\mathcal{L}}}

\newcommand{\vp}{\varphi}
\newcommand{\tr}{\mathrm{tr}}

\newcommand{\lw}{\left|}
\newcommand{\rw}{\right|}
\newcommand{\be}{\begin{equation}}
\newcommand{\ee}{\end{equation}}

\newcommand{\bt}{\begin{thm}}
\newcommand{\et}{\end{thm}}
\newcommand{\bc}{\begin{cor}}
\newcommand{\ec}{\end{cor}}
\newcommand{\bl}{\begin{lem}}
\newcommand{\el}{\end{lem}}

\newcommand{\avg}[1]{\langle#1\rangle}
\newcommand{\normm}[1]{{\left\vert\kern-0.25ex\left\vert\kern-0.25ex\left\vert #1 
    \right\vert\kern-0.25ex\right\vert\kern-0.25ex\right\vert}}

\renewcommand{\div}{\operatorname{div}}

\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$ }
\vcenter{\hbox{$#2#3$ }}\kern-.6\wd0}}

\usetikzlibrary{decorations.pathmorphing, arrows.meta, patterns}

\usepackage{marvosym}

\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$ }
\vcenter{\hbox{$#2#3$ }}\kern-.6\wd0}}

\newcommand{\ep}{\varepsilon}

\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{~\mathrm{d}}
\usepackage{verbatim}
\allowdisplaybreaks[2]
\hypersetup{hidelinks, pdfauthor={Zhonggan Huang},pdftitle={A simple instability test for one-phase Bernoulli cones in dimensions five and six}}

%% file: introduction.tex
\section{Introduction}\label{s.introduction}

A normal speed~$v$ gains~$Hv^2$ per unit area on the free boundary and costs Dirichlet energy in the interior. We extend the mean curvature~$H$ by a positive pressure~$r$. Its square keeps the test smooth even where the Hessian vanishes. For the restriction~$g$ of the cone to the sphere, set
\begin{equation*}
 p=\grad g\,,\qquad T=\grad^2g+gI\,,\qquad b=\tfrac12\grad |T|^2\,.
\end{equation*}
Our simplest test~$A$ and its accompanying tangent field are
\be\label{e.shortpair}
 \boxed{\displaystyle
  v_A=(|T|^2+r^2)^{1/3}\,,\qquad
  \mathcal J_A=\frac{\gamma^{(d)}b+\Pi^{(d)}(T)p}{v_A}\,.}
\ee
The term $\gamma^{(d)}$ depends only on~$|p|^2$ in dimension six and on~$|p|^2,g^2$ in dimension five. Neither~$b$ nor~$T$ enters this coefficient. More explicitly, for the polynomial~$\gamma$ in Table~\ref{t.eqcoeff},
\begin{equation*}
 \gamma^{(6)}=\gamma(|p|^2)\,,\qquad
 \gamma^{(5)}=
 \frac{\displaystyle\int_0^1\gamma(|p|^2+zg^2)\,z^{-1/2}(1-z)^{-1/6}\dd z}
      {\displaystyle\int_0^1 z^{-1/2}(1-z)^{-1/6}\dd z}\,.
\end{equation*}
Section~\ref{s.five} derives this weight, and Appendix~\ref{s.finite} gives an exact finite sum for the average.

In the interior the coefficients of the cubic~$\Pi^{(d)}$ depend only on~$g,p,T$ through the scalars
\begin{equation*}
 g,\quad |p|^2,\quad |T|^2,\quad \tr~T^3,\quad p\cdot T^k p\quad(k=1,2,3)\,.
\end{equation*}
Indeed, $2gr=1-g^2-|p|^2$ and~$g\grad r=-Tp-rp$ by~\lref{pressure}. Keeping~$r$ and~$\grad r$ in~\eref{cubic} and~\eref{cubicaverage} makes the smooth extension to the boundary explicit. Thus~$\mathcal J_A$ uses the five directions~$b,p,Tp,T^2p,T^3p$, and~$b$ occurs only linearly.

\subsection{The instability theorem}
For a ball~$B\subset\R^d$ and~$U\in H^1(B)$ the one-phase energy is
\be\label{e.energy}
 \Ea(U;B)=\int_B\lb |DU|^2+\one_{\{U>0\}}\rb\dd x\,.
\ee
An inner variation of~$U$ is a family~$U\circ\Psi_\ep^{-1}$, where~$\Psi_0$ is the identity and the smooth diffeomorphisms~$\Psi_\ep$ fix the complement of a compact subset of~$B$. We require the support of the variation to avoid the vertex. A stationary cone is unstable if the second derivative of~\eref{energy} at zero is negative for one such variation.

\begin{definition}[Smooth link]\label{d.link}
Let~$m=d-1$. A smooth Bernoulli link is a connected domain~$\Omega\subset \mathbb{S}^m$ with smooth nonempty boundary~$\Gamma$ and a function~$g\in C^\infty(\overline\Omega)$ satisfying
\be\label{e.link}
 \Delta g=-mg\,,\quad g>0\quad\text{in }\Omega\,,
 \qquad g=0\,,\quad \grad g=N\quad\text{on }\Gamma\,.
\ee
Here~$N$ is the inward unit conormal, $\nu=-N$ and~$H=\div_\Gamma N$. Derivatives without a Euclidean subscript are spherical. The associated cone is~$U(\varrho y)=\varrho g(y)$ for~$y\in\Omega$, extended by zero. We call the link nonflat if~$T=\grad^2 g+gI$ does not vanish identically.
\end{definition}

Write~$\dd\sigma$ and~$\dd S$ for the induced measures on~$\Omega$ and~$\Gamma$. We often suppress these measures. Set~$c_d=(d-2)^2/4$ and define
\be\label{e.form}
 Q_d(v)=\int_\Omega \lb |\grad v|^2+c_d v^2\rb\dd\sigma
             -\int_\Gamma Hv^2\dd S\,.
\ee
The constant~$c_d$ is the radial Hardy constant. Its precise role in the second variation is given in~\lref{variation}.

\begin{theorem}[Instability in dimensions five and six]\label{t.main}
Let~$d\in\{5,6\}$ and let~$(\Omega,g)$ be a nonflat smooth Bernoulli link. Put
\begin{equation*}
 r=\frac{1-g^2-|p|^2}{2g}\quad\text{in }\Omega\,,\qquad r=H\quad\text{on }\Gamma\,.
\end{equation*}
For test~$A$ in~\eref{shortpair}, the function~$v_A$ is smooth and strictly positive on~$\overline\Omega$ and~$\mathcal J_A$ is a smooth tangent field there. They satisfy
\be\label{e.main-flux}
 v_A=(|T|^2+H^2)^{1/3}\,,\qquad \mathcal J_A\cdot\nu=Hv_A^2
 \quad\text{on }\Gamma
\ee
and
\be\label{e.main-interior}
 \div\mathcal J_A\ge |\grad v_A|^2+\lambda_{A,d}v_A^2
 \quad\text{in }\Omega\,,\qquad
 \lambda_{A,5}=\frac83\,,\quad \lambda_{A,6}=4\,.
\ee
The inequality is strict wherever~$p\ne0$. Consequently~$Q_d(v_A)<0$, and~$U$ admits a compactly supported inner variation with negative second variation. There is also a weighted test~$B$ that proves instability with less computation.
\end{theorem}

\subsection{The critical dimension}
A nonnegative~$U\in H^1_{\loc}(\R^d)$ is a global minimizer if~$\Ea(U;B)\le\Ea(V;B)$ for every ball~$B$ and every~$V$ such that~$V-U\in H^1_0(B)$. One-homogeneity means that for each~$\varrho>0$ one has~$U(\varrho x)=\varrho U(x)$ for almost every~$x$. Define~$d_*$ to be the least dimension admitting a nonzero one-homogeneous global minimizer other than a half-space solution.

\begin{corollary}[Critical dimension]\label{c.dimension}
For~$1\le d\le6$ every nonzero one-homogeneous global minimizer of~\eref{energy} has the form
\begin{equation*}
 U(x)=(x\cdot e)_+\quad\text{for almost every }x\in\R^d\,,\qquad |e|=1\,.
\end{equation*}
The equality holds everywhere for the continuous representative. A nonflat minimizing cone exists in dimension seven. Consequently~$d_*=7$.
\end{corollary}

\subsection{Previous work}
Alt and Caffarelli~\cite{AC} developed the regularity theory for minimizers of~\eref{energy}. Weiss~\cite{Weiss} related the dimension of the singular set to the first dimension admitting a nonflat minimizing cone. Caffarelli, Jerison and Kenig~\cite{CJK} proved full regularity in dimension three. Jerison and Savin~\cite{JS}*{Theorem~1.1} proved that stable cones with smooth free boundary away from the vertex are flat through dimension four. Following the curvature method of Simons~\cite{Simons}, they tested stability with a function of the Hessian eigenvalues that gives different weights to the two signs. Appendix~\ref{s.four} revisits their argument using the ordinary Hessian norm.

De Silva and Jerison~\cite{DJ}*{Theorem~1.1} constructed a singular minimizing cone in dimension seven. For their family of~$O(d-k)\times O(k)$-invariant cones~$U_{d,k}$, $1\le k\le d-2$, Firester, Tsiamis and Wang~\cite{FTW}*{Theorem~1.1} proved instability for~$3\le d\le6$ and strict stability for~$d\ge7$. Other families can remain unstable above dimension seven. Carducci and Velichkov~\cite{CV}*{Theorem~1.1} proved that the cones from Cartan cubics are unstable in dimensions five, eight and fourteen and minimizing in dimension twenty-six.

OpenAI~\cite{OpenAI}*{Theorem~1.1} proved that every nonzero one-homogeneous global minimizer is a half-space solution through dimension six. Together with the example of De Silva and Jerison this gives~$d_*=7$. The argument in Sections~3--7 of~\cite{OpenAI} also rules out nonflat stable cones in dimensions five and six when the free boundary is smooth and one-sided away from the vertex, as recorded by Fern\'andez-Real~\cite{FRSurvey}*{Theorem~3 and Remark~4}. We give the explicit pair~\eref{shortpair} and prove the pointwise comparison~\eref{main-interior} directly on the original link in both dimensions.

A related question asks whether every entire classical stable solution is one-dimensional, without assuming homogeneity. Fern\'andez-Real and Serra~\cite{FRS}*{Theorem~1.1} proved this in dimension four. Long and Zhou~\cite{LZ}*{Theorem~1.1 and Corollary~1.2} used the stable-cone classification to obtain the conclusion in dimensions five and six.

Feldman~\cite{Formal} led the Lean formalization of the half-space classification for minimizers through dimension six. Our formalization uses his library for the geometry of the link and for dimension reduction. In a different setting, Feldman~\cite{FeldmanRegularity} proved large-scale Lipschitz estimates for almost minimizers in periodic media.

\subsection{Comparison of the tests}
OpenAI applies the test on a five-dimensional spherical link, using a suspension when the ambient dimension is five~\cite{OpenAI}*{Section~2.3 and Proposition~3.4}. On~$\{T\ne0\}$ the test in~\cite{OpenAI}*{(4.1), (5.2) and (5.6)} takes the form
\begin{equation*}
 h=|T|^{29/50}\sqrt{f(T/|T|,p,g)}\,.
\end{equation*}
The scalar polynomial~$f$ alone occupies 34 rows of Table~I in Appendix~A.2 of~\cite{OpenAI}. The associated field contracts a fourth-order tensor with~$\grad T/|T|$ and adds two vector terms. In~\eref{shortpair} the scalar uses two squares with unit coefficients. All dependence of the field on~$\grad T$ is through the one contraction~$b$. The scalar coefficients of the cubic still require a table. We give that table in Appendix~\ref{s.verification}.

This change also simplifies integration. The weighted estimate and angular cutoffs in~\cite{OpenAI}*{Sections~7.1--7.3} control the singular normalization at Hessian zeros and the ends of the suspended domain. Here~\lref{pressure} gives~$r>0$ everywhere on the closed link. In dimension five we use an extra direction in a local differentiation and take a finite average of the resulting coefficients on the original link. There is no integration over a suspended domain. Thus in either dimension we can integrate the pointwise comparison directly on~$\Omega$. The usual radial localization to obtain a compactly supported deformation of the cone is a separate step, proved in Appendix~\ref{s.variation}.

\subsection{Origin of the pressure}\label{s.pressure-origin}
During my exchanges with ChatGPT, I noticed that Aram Karakhanyan and Tom\'as Sanz-Perela~\cite{KSP}*{Sections~2.2 and~5} had already related the quotient defining~$r$ to mean curvature in the Alt--Phillips problem. For an Alt--Phillips solution~$\varphi$ with exponent~$0<\delta<2$, they set~$V=\beta\varphi^{1/\beta}$, where~$\beta=2/(2-\delta)$ and~$\alpha=\beta\delta$. Their Lemma~5.1 gives~$H=-(1+\alpha)V_{\nu\nu}$ at a smooth free boundary. Combining this with the equation for~$V$, they obtain at each regular point~$x_0$
\begin{equation*}
 \frac{1-|DV(x)|^2}{2V(x)}
 =\frac{\Delta_{\R^d}V(x)}{\alpha}
 \ \longrightarrow\ \frac{H(x_0)}{1+\alpha}
 \qquad (x\to x_0,\ V(x)>0)\,.
\end{equation*}
They explain how the curvature term in the Bernoulli stability inequality emerges formally as~$\alpha\downarrow0$ and also give a direct derivation of that inequality at~$\alpha=0$.

At~$\alpha=0$ we can no longer divide the equation by~$\alpha$. The quotient on the left, evaluated at~$V=U$ and unit radius, is exactly~$r$. Its numerator~$1-g^2-|p|^2$ appears as a nonnegative weight in~\cite{OpenAI}*{Section~4 and (6.2)}. We divide it by~$2g$ to extend~$H$ into the link and use the square of this extension in~\eref{shortpair}.

We arrived at this quotient by comparing level-set fluxes. Colding~\cite{Colding}*{Section~2} and Colding and Minicozzi~\cite{CM}*{Section~1.1} weight a flux by the squared gradient. For the Green function distance~$\ell=G^{1/(2-n)}$ this gives~$a^{1-n}\int_{\{\ell=a\}}|\grad\ell|^3$. Yan and Zhu~\cite{YZ}*{Theorem~2.4} study a proper harmonic potential~$h$ with homogeneous Neumann data on the side boundary. When the Ricci curvature and the second fundamental form of the side boundary are nonnegative, the derivative of~$\int_{\{h=a\}}|\grad h|^3$ is nondecreasing at positive regular levels.

For a Bernoulli cone the squared speed is~$|DU|^2=g^2+|p|^2$. On a regular level~$\Sigma_a=\{g=a\}$ we therefore compare
\begin{equation*}
 F(a)=\int_{\Sigma_a}|p|\,,\qquad
 A(a)=\int_{\Sigma_a}|DU|^2|p|=\int_{\Sigma_a}|p|^3+a^2F(a)\,.
\end{equation*}
The last term accounts for the radial derivative of~$U$. Since~$|DU|=1$ on~$\Gamma$, the two fluxes agree at~$a=0$. Their first-order difference singles out the pressure,
\begin{equation*}
 \frac{F(a)-A(a)}{2a}
   =\int_{\Sigma_a}\underbrace{\frac{1-g^2-|p|^2}{2g}}_{r}\,|p|
   \ \longrightarrow\ \int_\Gamma H\qquad(a\downarrow0)\,.
\end{equation*}
Indeed, on~$\Gamma$ we have~$\pt_Ng=1$ and~$\pt_N(g^2+|p|^2)=2\,N\cdot TN=-2H$. Thus division by~$2g$ recovers the mean curvature pointwise. Section~\ref{s.geometry} derives the corresponding monotonicity identity on the sphere.

\subsection{Proof strategy}
By the divergence theorem and~\eref{main-flux},
\begin{equation*}
 -Q_d(v_A)=\int_\Omega\big(\div\mathcal J_A-|\grad v_A|^2-c_dv_A^2\big)\,.
\end{equation*}
It suffices to prove that the integrand is nonnegative everywhere and positive on an open set. Sections~\ref{s.geometry} and~\ref{s.currents} compute the flux and divergence. For~\eref{shortpair} the decisive step is~\lref{equalidentity}. It expresses the interior difference, after multiplication by a positive scalar, as a sum of six matrix contractions at the prescribed logarithmic derivative. Exact computation verifies the identity and the signs of the coefficient matrices. The conclusion then follows by taking traces of products of positive semidefinite matrices.

The equal-weight proof proceeds from~\lref{fixed} to the dimension-five calculation in~\sref{five} and the conclusion in~\sref{conclusions}. The proof for weighted test~$B$ allows an arbitrary vector in place of the logarithmic derivative. It yields four nonnegative terms in~\pref{fourgroups}. Section~\ref{s.products} explains the freedom in this decomposition and is independent of the equal-weight argument. Appendix~\ref{s.four} gives a hand proof in dimension four. Appendices~\ref{s.verification} and~\ref{s.data} give the exact checks, the program and all integer inputs.

\subsection{Lean formalization}\label{s.lean}
The Lean~4 development proves the half-space classification in dimensions five and six. On a selected nonflat component of a hypothetical minimizing cone with an isolated singularity at the origin, it verifies the boundary flux identity and the strict inequality~$Q_d(v)<0$ for each test. This contradicts the spherical stability inequality. The classification follows by dimension reduction using the lower-dimensional results in Feldman's Lean library~\cite{Formal}. The proof for arbitrary smooth links and the construction of the inner variation are given in this paper.

The Lean proofs, a \href{https://github.com/zhongganpage/bernoulli-cone-instability/blob/main/paper/correspondence.md}{guide to the theorem names} and instructions for reproducing the checks are at
\begin{center}
 \url{https://github.com/zhongganpage/bernoulli-cone-instability}
\end{center}

\subsection*{Acknowledgement and declaration of AI use}
I thank Zetian Yan for a recent talk at Westlake University, in which a monotone quantity associated with level sets became the main inspiration for my approach. For earlier work on such quantities, see~\sref{pressure-origin}.

I set out to simplify the instability test in~\cite{OpenAI} and directed the search with the help of ChatGPT~6.3~Astra and earlier versions of ChatGPT. When progress stalled, I gave ChatGPT the paper of Yan and Zhu~\cite{YZ} and suggested adapting the level-set argument to Bernoulli cones. In that exchange ChatGPT suggested using the quotient~$r$ in the test function, which led to~\eref{shortpair}. The models also helped construct the vector fields, derive the divergence identities, find nonnegative decompositions, write the verification program and draft the manuscript.

I have not yet studied all the proofs closely enough to claim a full understanding of them. I hope the simplicity of the test function will encourage further work. A conceptual explanation of why it works and a simpler proof of the instability inequality would each be a valuable contribution.

%% file: geometry.tex
\section{Curvature and the pressure}\label{s.geometry}

The height~$g$ determines a harmonic function on the cone~$\Oa=\{\varrho y:\varrho>0,\ y\in\Omega\}$. Its Euclidean Hessian has a zero radial direction. At~$\varrho y$ the polar-coordinate formulas are
\be\label{e.polar}
 DU=gy+p\,,\qquad D^2U=\varrho^{-1}(0\oplus T)\,,\qquad
 \Delta_{\R^d}U=\varrho^{-1}(\Delta g+mg)=0\,,
\ee
where~$p=\grad g$. In particular~$|DU|=1$ on the side. To see the Hessian formula, differentiate~$gy+p$ in a unit direction~$X$ tangent to the sphere at radius one. The radial terms~$(Xg)y$ and~$-(p\cdot X)y$ cancel and the angular part is~$gX+\grad_Xp$. Homogeneity gives the factor~$\varrho^{-1}$.

\subsection{The curvature tensor}
We identify vectors and covectors by the spherical metric. Write
\begin{equation*}
 G=\grad^2 g=T-gI\,,\qquad B_{ijk}=\grad_i T_{jk}\,,\qquad
 w=|T|\,,\quad b=B:T\,,\quad \tau=\tr~T^3\,.
\end{equation*}
The colon denotes contraction, so~$w^2=T:T$ and~$b_i=B_{ijk}T_{jk}$. At zeros of~$T$ we differentiate only the smooth square~$w^2$. We work in orthonormal frames and sum repeated indices. On~$\Gamma$ let~$L_\Gamma X=\grad_XN$ for~$X\in T\Gamma$.

\begin{lemma}\label{l.codazzi}
The tensor~$T$ has zero trace, and~$B$ is totally symmetric and trace free. In particular
\be\label{e.simons}
 \div T=0\,,\qquad \Delta T=mT\,,\qquad
 b=\tfrac12\grad(w^2)\,,\qquad \div b=|B|^2+mw^2\,.
\ee
On~$\Gamma$ the tangential and normal blocks of~$T$ are~$L_\Gamma$ and~$-H$ and its mixed entries vanish.
\end{lemma}

\begin{proof}
Equation~\eref{link} gives~$\tr~T=0$. On the unit sphere we use~$\mathrm{Rm}(X,Y)Z=\avg{Y,Z}X-\avg{X,Z}Y$. The commutator~$[\grad_i,\grad_j]p_k=\delta_{ik}p_j-\delta_{jk}p_i$ cancels the derivatives of~$gI$ in~$B_{ijk}-B_{jik}$. Symmetry in the last two indices and differentiation of the trace give the assertions about~$B$. Commuting once more gives
\begin{equation*}
 \Delta T_{ij}=\grad_k\grad_i T_{kj}
 =[\grad_k,\grad_i]T_{kj}=mT_{ij}-\delta_{ij}\tr~T\,.
\end{equation*}
The two formulas for~$b$ follow by differentiation. At the boundary, differentiate~$p=N$ along~$\Gamma$ and use~$g=0$ to obtain~$TX=L_\Gamma X$ for every tangent~$X$. Symmetry and zero trace give~$TN=-HN$.
\end{proof}

\subsection{The defect of the squared speed}
Put~$t=|p|^2$, $u=1-t$, $R=Tp$ and~$\psi=(g^2+t)/2$. The scalar~$u$ in the coefficient formulas always denotes~$1-t$. We reserve~$U$ for the cone.

\begin{lemma}\label{l.pressure}
The pressure~$r=(1/2-\psi)/g$ extends smoothly and positively to~$\overline\Omega$, with~$r=H$ on~$\Gamma$. With~$E=\grad r$, $e=p\cdot E$ and~$W_p=R+rp$, one has
\begin{align}
 \grad\psi&=R\,,&\Delta\psi&=w^2\,,&\pt_\nu\psi&=H\quad\text{on }\Gamma\,,\label{e.psi}\\
 u&=g(2r+g)\,,&gE&=-W_p\,,&g\Delta r&=mgr-w^2-2e\,.\label{e.pressure}
\end{align}
In particular, $\int_\Omega w^2=\int_\Gamma H$ and~$t+g^2<1$ in~$\Omega$.
\end{lemma}

\begin{proof}
Since~$\grad p=G$, we have~$\grad\psi=gp+Gp=Tp$. By~\lref{codazzi}, $\div(Tp)=T:G=w^2$. On the boundary, $\psi=1/2$ and~$R=-HN$. This proves~\eref{psi} and the integral identity. The nonflatness assumption and connectedness imply~$\psi<1/2$ inside by the strong maximum principle. The Hopf lemma gives~$H>0$ on~$\Gamma$.

The inward derivative of~$g$ is one at the boundary. Thus~$g$ is a smooth boundary coordinate. In coordinates~$(y,g)$ the quotient of~$h=1/2-\psi$ by~$g$ equals~$\int_0^1\pt_g h(y,sg)\dd s$. Its boundary value is~$\pt_N h=H$. This proves the extension and shows that~$r$ has a positive minimum. Differentiating~$gr=1/2-\psi$ once and twice gives~\eref{pressure}. At the boundary the last identity yields~$\pt_Nr=-w^2/2$.
\end{proof}

\subsection{The level-set identity}
For a harmonic function~$h$ with homogeneous Neumann data, the divergence theorem on a compact slab gives
\begin{equation*}
 \frac{\dd}{\dd a}\int_{\{h=a\}}\phi|\grad h|
 =\int_{\{h=a\}}\pt_{\grad h/|\grad h|}\phi
\end{equation*}
at regular levels. Indeed, the side flux of~$\phi\grad h$ vanishes. Taking~$\phi=1$ gives a constant flux. Taking~$\phi=|\grad h|^2$ gives the derivative studied by Yan and Zhu~\cite{YZ}*{Theorem~2.4}. The Bochner formula and the second fundamental form of the side boundary control its change.

For the spherical height the equation~$\Delta g=-mg$ contributes a correction. Write~$n=p/|p|$ on~$\Sigma_a$. Integrating~$\div(\phi p)=\grad\phi\cdot p-mg\phi$ over a regular slab and using coarea gives
\begin{equation*}
 \frac{\dd}{\dd a}\int_{\Sigma_a}\phi|p|
 =\int_{\Sigma_a}\pt_n\phi-ma\int_{\Sigma_a}\frac{\phi}{|p|}\,.
\end{equation*}
Take~$\phi=q=2\psi$ and recall~$F,A$ from the introduction. By~\eref{psi}, $\Delta q=2w^2$. Since the outward normal to~$\{g>a\}$ is~$-n$,
\begin{equation*}
 I(a):=A'(a)+ma\int_{\Sigma_a}\frac{q}{|p|}
 =\int_{\Sigma_a}\pt_n q=-2\int_{\{g>a\}}w^2\,.
\end{equation*}
Consequently~$I(b)-I(a)=2\int_{\{a<g<b\}}w^2\ge0$ for any two positive regular values~$a<b$, even if the intervening slab contains critical points.

At the boundary the correction vanishes. Taking~$\phi=1$ gives~$F'(0)=0$, while~$A'(0)=-2\int_\Omega w^2$. The derivatives here are from the right. Since~$F(0)=A(0)$, we obtain
\be\label{e.fluxdefect}
 \int_{\Sigma_a}r|p|=\frac{F(a)-A(a)}{2a}
 \ \longrightarrow\ -\tfrac12 A'(0)=\int_\Omega w^2=\int_\Gamma H\,.
\ee
The smooth collar and~$|p|=1$ on~$\Gamma$ justify the limit. The instability proof uses the pointwise conclusion of~\lref{pressure}.

%% file: currents.tex
\section{Two tests and their boundary flux}\label{s.currents}

Both tests take the value~$(w^2+H^2)^{1/3}$ on the boundary. Test~$A$ gives the two squares~$w^2$ and~$r^2$ equal weights. Test~$B$ weights the curvature according to the direction of~$p$ and the speed~$|p|$. In each case we choose a tangent field whose normal component gives exactly the boundary term in the stability inequality.

\subsection{The comparison operator}

We first explain the common form of the tests. Given a positive scalar~$P$ and a tangent field~$C$ of class~$C^1$, set
\begin{equation*}
 v=P^{1/3}\,,\qquad \mathcal J=C/v\,.
\end{equation*}
Then~$\mathcal J\cdot\nu=Hv^2$ is equivalent to the linear condition~$C\cdot\nu=HP$. The interior comparison also becomes linear in the pair~$(P,C)$ once we fix an auxiliary vector.

\begin{definition}\label{d.comparison}
For~$\lambda\in\R$ and a tangent vector~$Z$ at the point of evaluation, put
\be\label{e.comparison}
 \La_{P,C,\lambda}(Z)=\div C-\lambda P+(\grad P+C)\cdot Z+2P|Z|^2\,.
\ee
We write~$\La(Z)=\La_{P,C,4}(Z)$ for the weighted pair below.
\end{definition}

\begin{lemma}\label{l.operator}
For~$Z_*=-\grad\log v$ one has
\be\label{e.comparison-root}
 \La_{P,C,\lambda}(Z_*)=v\lb\div\mathcal J-|\grad v|^2-\lambda v^2\rb\,.
\ee
At every point the minimum over all~$Z$ is~$\div C-\lambda P-|\grad P+C|^2/(8P)$.
\end{lemma}

\begin{proof}
Since~$\grad P=-3PZ_*$ and~$\div(C/v)=(\div C+C\cdot Z_*)/v$, the two terms involving~$\grad P\cdot Z_*$ and~$2P|Z_*|^2$ sum to~$-P|Z_*|^2=-v|\grad v|^2$. This proves~\eref{comparison-root}. Completing the square gives
\begin{equation*}
 \La_{P,C,\lambda}(Z)=2P\lw Z+\frac{\grad P+C}{4P}\rw^2
   +\div C-\lambda P-\frac{|\grad P+C|^2}{8P}\,.\qedhere
\end{equation*}
\end{proof}

For the weighted pair we will prove strict positivity for every~$Z$ at a regular point. This freedom will allow us to average the numerator and the scalar separately in dimension five. For the equal-weight pair the proof uses the specific logarithmic derivative in~\eref{comparison-root}.

\subsection{The weighted pair}

We give the formulas for ambient dimension six, so~$m=5$. The boundary calculations will be independent of~$m$. In addition to the notation above, write
\begin{equation*}
 a=p\cdot R\,,\qquad s_R=|R|^2\,,\qquad j=R\cdot TR\,,\qquad
 c=B:T^2\,,\qquad B_q=B(q,\cdot,\cdot)\,.
\end{equation*}

Thus~$c_i=B_{ijk}(T^2)_{jk}$ and~$B_q$ is a symmetric endomorphism. The coefficients in the next two definitions are fixed polynomials, specified in Appendix~\ref{s.verification}. We keep them as symbols to separate the geometric identities from the choice of numbers.

\begin{definition}[Weighted test~$B$]\label{d.weighted}
Take~$v=P^{1/3}$ and~$\mathcal J=C/v$, where
\be\label{e.weightedP}
 P=\theta_0(t)(w^2+r^2)+\theta_1(t)w^2+\theta_2(t)(tw^2-s_R)+\theta_3g^2|E|^2\,.
\ee
The weights~$\theta_i$ in~\eref{theta} are nonnegative on~$[0,1]$. The first is strictly positive and~$(\theta_0,\theta_1,\theta_2)(1)=(1,0,0)$. Introduce the four fields
\begin{equation*}
 \begin{aligned}
 J_0&=tb-B_pR\,, & S_0&=T(B_pp)-p(p\cdot b)\,,\\
 P_0&=g\lb |E|^2p-2eE\rb\,, & X&=p(R\cdot E)-Re\,.
 \end{aligned}
\end{equation*}

Group the numerator according to the quantities that must be differentiated,
\be\label{e.weightedC}
 C=\underbrace{\beta_b b+\beta_J J_0+\beta_S S_0}_{\text{curvature derivatives}}
    +\underbrace{\beta_P P_0+\beta_X X}_{\text{pressure derivatives}}
    +\underbrace{\sum_{i=0}^3 F_i T^ip}_{\text{powers of }T}\,.
\ee
Here~$\beta_b$ is quadratic in~$t$, $\beta_J,\beta_S$ are affine and~$\beta_P,\beta_X$ are constant. The four polynomials~$F_i$ are given immediately after~\eref{weightedcoeff}.
\end{definition}

The term~$tw^2-s_R$ measures the part of the curvature acting on directions perpendicular to~$p$. In a frame with first vector~$p/|p|$, it equals~$t$ times the sum of the squared norms of the remaining columns of~$T$. It vanishes at~$p=0$. Thus~$P\ge(\min\theta_0)r^2>0$. For differentiation we use~$g^2|E|^2=|W_p|^2=s_R+2ra+r^2t$. The three groups of terms in the current have different roles. The contractions in~$J_0,S_0$ eliminate fourth derivatives of~$g$ by a commutator. In~$P_0,X$ the apparent second derivatives of~$r$ reduce to its trace or cancel by symmetry. The four directions~$T^ip$ require only one derivative of~$T$.

\subsection{The equal-weight pair}

\begin{definition}[Equal-weight test~$A$]\label{d.equal}
Put
\begin{equation*}
 K=w^2+r^2\,,\qquad v_0=K^{1/3}\,,\qquad \mathcal J_0=C_0/v_0\,.
\end{equation*}
With~$\mathcal S=-g(|E|^2p+eE)/2$ define
\be\label{e.equalC}
 C_0=\gamma(b+\tau p)+c_*\mathcal S+\sum_{i=0}^3 f_i T^ip\,.
\ee

Here~$\gamma$ is a polynomial in~$t$, $c_*$ is constant and~$f_i$ are the scalar polynomials specified in Table~\ref{t.eqcoeff}. We combine~$b$ and~$\tau p$ because their cubic boundary terms cancel.
\end{definition}

The field has a short equivalent expression. Set~$R=Tp$, $E=\grad r$ and~$e=p\cdot E$ as before. Since~$gE=-R-rp$, we have
\begin{equation*}
 2\mathcal S=(R\cdot E+2re)p+eR\,.
\end{equation*}
Thus only one vector involving~$\grad T$ occurs, namely~$b=\tfrac12\grad(w^2)$. The other four are obtained by successively applying~$T$ to~$p$. Explicitly,
\be\label{e.cubic}
 \begin{aligned}
 \Pi(\xi)&=\sum_{i=0}^3 f_i\xi^i+\gamma\tau+
       \tfrac12 c_*\big(R\cdot E+(\xi+2r)e\big)\,,\\
 C_0&=\gamma b+\Pi(T)p\,.
 \end{aligned}
\ee
Here the constant term of a polynomial acts by a multiple of the identity. The formula extends to~$\Gamma$ without division by~$g$. We use~\eref{equalC} for differentiation because the factor~$g$ in~$\mathcal S$ cancels the denominator in the pressure equation.

For the prescribed slope define
\begin{equation*}
 Z_0=\frac{b+rE}{K}\,,\qquad D_Z=b+rE-KZ\,.
\end{equation*}
As~$\grad K=2(b+rE)$, we have~$-\grad\log v_0=-2Z_0/3$. Consequently the quadratic polynomial
\be\label{e.phi}
 \Phi(Z)=\div C_0-\frac23 C_0\cdot Z-K\lb 4+\frac49|Z|^2\rb
\ee
has the value
\begin{equation*}
 \Phi(Z_0)=\La_{K,C_0,4}(-2Z_0/3)
 =v_0\lb\div\mathcal J_0-|\grad v_0|^2-4v_0^2\rb\,.
\end{equation*}
In particular, we may add any multiple of the vector constraint~$D_Z=0$ in the form~$\Lambda\cdot D_Z$ before evaluating at~$Z_0$. We use this freedom for test~$A$ in~\sref{positive}.

\subsection{The boundary flux}

The key contraction at the boundary is~$b\cdot\nu$. Its cubic part is~$\tau$, which has no prescribed sign. In~\eref{equalC} the term~$\tau p$ cancels it directly. In~\eref{weightedC} it cancels between the derivative terms and the coefficient of~$p$.

\begin{lemma}\label{l.flux}
On~$\Gamma$, both pairs satisfy
\begin{equation*}
 P=K=w^2+H^2\,,\qquad C\cdot\nu=C_0\cdot\nu=H(w^2+H^2)\,.
\end{equation*}
In particular~$\mathcal J\cdot\nu=Hv^2$ and~$\mathcal J_0\cdot\nu=Hv_0^2$.
\end{lemma}

\begin{proof}
We have~$p=N=-\nu$, $Tp=-Hp$, $r=H$, $t=1$ and~$g=u=0$, giving the first assertion. Write~$L=\grad_\Gamma N$. Differentiating~$TN=-HN$ along a tangent vector~$\xi$ and pairing with a tangent vector~$\eta$ gives
\begin{equation*}
 B(\xi,N,\eta)=-H\avg{L\xi,\eta}-\avg{L^2\xi,\eta}\,.
\end{equation*}
Hence~$B_\nu|_{T\Gamma}=L^2+HL$. Since~$B_\nu$ is trace free and~$\tr~L=H$, we get~$B_\nu(N,N)=-\tr~L^2-H^2=-w^2$. Contracting with~$T$ yields
\be\label{e.bflux}
 b\cdot\nu=\tr~L^3+H\tr~L^2+Hw^2=\tau+2Hw^2\,.
\ee
The normal components of~$(T^3p,T^2p,Tp,p)$ are~$(H^3,-H^2,H,-1)$, and~$P_0,X,\mathcal S$ vanish.

For the weighted numerator, use~\eref{bflux} to compute
\begin{align*}
 J_0\cdot\nu&=b\cdot\nu-B_\nu(p,R)=\tau+Hw^2\,,\\
 S_0\cdot\nu&=-HB_\nu(p,p)+p\cdot b=-\tau-Hw^2\,.
\end{align*}

To see what the coefficients must accomplish, put~$\mathfrak b(F)=H^3F_3-H^2F_2+HF_1-F_0$ and evaluate every coefficient at the boundary. The two necessary flux equations reduce to
\begin{align*}
 \mathfrak b(F)&=H(w^2+H^2)-\beta_b(\tau+2Hw^2)-(\beta_J-\beta_S)(\tau+Hw^2)\,,\\
 \mathfrak b(f)&=H(w^2+H^2)-2\gamma Hw^2\,.
\end{align*}
These are identities in just three quantities, $\tau$, $Hw^2$ and~$H^3$. Substitution of the polynomials gives the two identities as detailed in Appendix~\ref{s.verification}, equation~\eref{endpointcheck}. Dividing by the corresponding positive cube root gives~\eref{main-flux} for test~$A$ and the same boundary identities for test~$B$.
\end{proof}

\subsection{Eliminating fourth derivatives}

We keep the link dimension~$m$ in the derivative formulas to exhibit where it enters the divergence. Our convention is~$(\grad V)_{ij}=\grad_i V_j$. All contractions below are taken in an orthonormal frame geodesic at the point.

\begin{lemma}\label{l.currentcomm}
The terms in the two fields involving~$B$ have divergences
\begin{align*}
 \div b&=|B|^2+mw^2\,,\\
 \div(b+\tau p)&=|B|^2+mw^2+3c\cdot p-mg\tau\,,\\
 \div J_0&=t|B|^2-|B_p|^2+m(tw^2-s_R)+b\cdot R-gb\cdot p-c\cdot p\,,\\
 \div S_0&=-tw^2+2c\cdot p+(m-1)g b\cdot p-b\cdot R-|B_p|^2\,.
\end{align*}
\end{lemma}

\begin{proof}
Since~$B_{jkl}=\grad_kT_{jl}$, commuting the derivatives on the unit sphere gives
\be\label{e.currentcomm}
 \grad_i B_{jkl}-\grad_k B_{ijl}
 =\delta_{ij}T_{kl}-\delta_{kj}T_{il}
   +\delta_{il}T_{jk}-\delta_{kl}T_{ij}\,.
\ee
Tracing in~$i,j$ gives~$\grad_iB_{ikl}=mT_{kl}$. Differentiating the two factors in~$b=B:T$ gives the first formula. The second follows from~$\grad\tau=3c$ and~$\div p=-mg$. Further,
\begin{equation*}
 \div B_p=mR+b\,,\qquad D_R:=\grad R=B_p+GT\,,
\end{equation*}
since~$B:G=b$ and~$\grad p=G$. Thus
\begin{align*}
 \div(tb)&=2(R-gp)\cdot b+t(|B|^2+mw^2)\,,\\
 \div(B_pR)&=(mR+b)\cdot R+|B_p|^2+c\cdot p-gb\cdot p\,.
\end{align*}
Their difference gives the third formula.

For~$S_0$ the two products must be differentiated before using~\eref{currentcomm}. The identities~$\div T=0$ and~$TG=T^2-gT$ give
\begin{align*}
 \div(TB_pp)&=T_{ia}p_jp_k\grad_iB_{ajk}+2(c\cdot p-gb\cdot p)\,,\\
 \div\lb p(p\cdot b)\rb
 &=T_{ia}p_jp_k\grad_jB_{iak}+|B_p|^2+b\cdot R-(m+1)g b\cdot p\,.
\end{align*}
Indeed, each derivative of~$p$ in the first product contributes~$(T^2-gT):B_p$, and differentiating~$T$ in~$b$ in the second gives~$p_ip_jB_{ikl}B_{jkl}=|B_p|^2$. In the difference the four terms on the right of~\eref{currentcomm}, contracted with~$T_{ia}p_jp_k$ in the order~$(i,a,j,k)$, contribute~$0,-s_R,s_R,-tw^2$. This proves the last formula.
\end{proof}

\subsection{The pressure terms}

A single product rule gives the pressure contribution to both comparisons. For a real number~$\sigma$ set~$V_\sigma=g(|E|^2p+\sigma eE)$. Then~$P_0=V_{-2}$ and~$\mathcal S=-V_1/2$. In the first case the Hessian term~$\grad^2r(p,E)$ cancels before the pressure equation is used.

\begin{lemma}\label{l.currentpressure}
Write~$A_E=t|E|^2+2e^2+2E\cdot TW_p$. Then
\begin{align*}
 \div P_0&=A_E-(m-2)|W_p|^2+2e(w^2-mgr)\,,\\
 \div\mathcal S&=A_E+\frac{m+4}{2}|W_p|^2+\frac32 B(p,p,E)+\frac12 e(w^2-mgr)\,,\\
 \div X&=B(p,p,E)-mgR\cdot E-w^2e\,.
\end{align*}
\end{lemma}

\begin{proof}
Put~$Y=\grad^2r$. Differentiating~$gE=-R-rp$ gives
\begin{equation*}
 gY=-B_p-(T+rI)G-E\otimes p-p\otimes E\,.
\end{equation*}
Its trace gives~$g\Delta r=-w^2+mgr-2e$. Since~$(T+rI)Gp=TW_p-gW_p$, we have
\begin{equation*}
 gY(p,E)=-B(p,p,E)-E\cdot TW_p-|W_p|^2-e^2-t|E|^2\,.
\end{equation*}
Use~$\grad e=GE+Yp$ to obtain
\begin{align*}
 \div V_\sigma
 & = t|E|^2+\sigma e^2-mg^2|E|^2
    +(2+\sigma)gY(p,E)+\sigma gG(E,E)+\sigma ge\Delta r\\
 & = -(1+\sigma)A_E-(m+2+2\sigma)|W_p|^2
     -(2+\sigma)B(p,p,E)-\sigma e(w^2-mgr)\,.
\end{align*}
In the second line we used~$gG(E,E)=-E\cdot TW_p-|W_p|^2$. Substitution of~$\sigma=-2,1$ proves the first two identities. For~$X$ the product rule gives
\begin{equation*}
 \div X=-mgR\cdot E+(\grad_pR-GR)\cdot E-w^2e+Y(p,R)-Y(R,p)\,.
\end{equation*}
The Hessian is symmetric, and~$\grad_pR-GR=B_pp$.
\end{proof}

\subsection{The remaining product rules}

For~$q=0,1,2,3$ the divergence of~$T^q p$ is given by
\begin{align*}
 \div p&=-mg\,,&\div R&=w^2\,,\\
 \div(TR)&=b\cdot p+\tau-gw^2\,,&
 \div(T^2R)&=b\cdot R+c\cdot p+\tr~T^4-g\tau\,.
\end{align*}
Indeed, $\div T=0$ and~$\div(T^2)=b$. Contracting~$D_R=B_p+GT$ with~$T$ and~$T^2$ gives the last two identities. To differentiate the coefficients we use
\begin{align*}
 \grad g&=p\,,&\grad r&=E\,,&\grad t&=2Gp\,,\\
 \grad(w^2)&=2b\,,&\grad\tau&=3c\,,&\grad s_R&=2D_R R\,.
\end{align*}
The derivatives of~$a,j,|W_p|^2$ follow by differentiating~$p\cdot Tp$, $R\cdot TR$ and~$(R+rp)\cdot(R+rp)$, respectively. Since~$D_R$ is symmetric, they are
\begin{align*}
 \grad a&=B_pp+2GR\,,\\
 \grad j&=B_RR+2D_R TR\,,\\
 \grad |W_p|^2&=2(D_R+rG+E\otimes p)W_p\,.
\end{align*}
For a polynomial~$q(t,u)$ the chain rule gives~$\grad q=(\pt_t q-\pt_u q)\grad t$. Applying~$\div(hV)=\grad h\cdot V+h\div V$ to each summand of~\eref{weightedC} and~\eref{equalC} now expresses both comparisons entirely in terms of~$g,p,T,B,r,E$ and the auxiliary vector. In~\sref{positive} we use these formulas with~$m=5$.

%% file: positivity.tex
\section{The two local inequalities}\label{s.positive}

The vector~$p$ distinguishes one direction in the five-dimensional tangent space. Its orthogonal complement has dimension four, where the trace condition gives two sharp inequalities for the transverse curvature. For the weighted test we use them to complete a square in the transverse part of~$B$. For the equal-weight test we use them to build six positive semidefinite matrices. The difference between the arguments is the freedom to vary the vector~$Z$ in~\sref{currents}.

\subsection{Where computation enters}

Choose the frame along~$p$ only after differentiating the field. The resulting expression is a polynomial in scalar, vector and tensor entries after positive denominators are cleared. An expansion alone gives little information about its sign. Even the product of a nonnegative scalar and a square can have negative coefficients. We instead retain inner products and look for quadratic forms on lists of tensors that transform in the same way under a change of the transverse frame.

For~$B$ the aim is to write the comparison as four terms. The scalar part contains no preferred transverse direction. The vector part measures how far the gradient direction is from being an eigenvector of the Hessian. The tensor part records the curvature within a level. All three may vanish, so we retain a positive term involving pressure. For~$A$ prescribing the slope allows us to add a multiple of its defining equation. The result is a sum of six matrix contractions.

Two facts require exact computation in each construction. First, the proposed sum must reproduce every term in the divergence, including all mixed products. Second, its coefficient matrices have to be positive simultaneously for a continuum of speeds. Lemmas~\ref{l.weightedidentity} and~\ref{l.equalidentity} state these facts. The square completion in~\pref{fourgroups} and the trace argument in~\lref{fixed} explain how the signs follow from them. Appendix~\ref{s.verification} verifies both lemmas. Thus one can follow the instability argument without reading a matrix entry.

\subsection{Transverse tensors}

Throughout this section the link dimension is~$m=5$. We assume~$g,r>0$, $0<t<1$ and the pointwise identities of~\sref{currents}. In particular, $gE=-W_p$ and~$2gr=1-g^2-t$. We put
\begin{equation*}
 f=\sqrt t\,,\qquad n=p/f\,,\qquad u=1-t\,,\qquad s=t/u\,,\qquad x=g/u\,.
\end{equation*}
In the orthogonal splitting~$\R n\oplus n^\perp$ write
\begin{equation*}
 T=\begin{pmatrix}A&\xi^\top\\ \xi&D-AI/4\end{pmatrix},
 \qquad Z=f(zn+k),\qquad B=f\widehat B\,.
\end{equation*}
Then~$\tr~D=0$. Put~$S=|D|^2$. All tensor products carry the Euclidean inner product, with both orders of each off-diagonal entry counted. Write~$\odot$ for averaged symmetrization and~$\circ$ for orthogonal projection to the trace-free subspace. For matrices this projection takes~$M$ to~$M-(\tr~M)I/4$.

\begin{definition}\label{d.transverse}
Let~$B_i$ be the trace-free part of the restriction of~$\widehat B$ to~$i$ transverse arguments and~$3-i$ copies of~$n$. Thus~$B_0$ is a scalar and~$B_1$ is a vector. On~$n^\perp$ set
\begin{align*}
 \langle a,b\rangle_D&=S\,a\cdot b-\tfrac43 Da\cdot Db\,,\\
 \Ha(a)&=(a\odot D)^\circ\,,\qquad
 \Delta_D=\tfrac7{12}S^2-\tr~D^4\,.
\end{align*}
\end{definition}

\begin{lemma}\label{l.transverse}
The form~$\langle\cdot,\cdot\rangle_D$ is positive semidefinite and~$\Delta_D\ge0$. Moreover,
\be\label{e.cubicnorm}
 |\Ha(a)|^2=\tfrac89|Da|^2+\tfrac13\langle a,a\rangle_D\,.
\ee
\end{lemma}

\begin{proof}
If~$\ell$ is an eigenvalue of~$D$, the remaining three sum to~$-\ell$. Thus~$S\ge\ell^2+\ell^2/3$. This proves the first assertion in an eigenbasis. Write the four eigenvalues as
\begin{equation*}
 \ell_1+\ell_2+\ell_3,\qquad \ell_1-\ell_2-\ell_3,\qquad -\ell_1+\ell_2-\ell_3,\qquad -\ell_1-\ell_2+\ell_3\,,
\end{equation*}
where~$\ell_1,\ell_2,\ell_3$ are half the sums of the first eigenvalue with each of the others. Direct expansion gives
\begin{equation*}
 \Delta_D=\tfrac83\lb(\ell_1^2-\ell_2^2)^2+(\ell_2^2-\ell_3^2)^2+(\ell_3^2-\ell_1^2)^2\rb\,.
\end{equation*}
For the last assertion put~$J(a)_{ijk}=a_i\delta_{jk}+a_j\delta_{ik}+a_k\delta_{ij}$. Then~$\tr~J(a)=6a$ and~$Y:J(a)=3\tr(Y)\cdot a$ for a symmetric cubic~$Y$. Consequently~$Y-Y^\circ=J(\tr~Y)/6$ and~$|Y-Y^\circ|^2=|\tr~Y|^2/2$. In particular,
\begin{equation*}
 B_3=\widehat B|_{(n^\perp)^3}+J(B_1)/6
\end{equation*}
by the trace equation for~$\widehat B$. By symmetry and trace freeness, $B_3:\Ha(a)=(B_3:D)\cdot a$, where~$(B_3:D)_i=(B_3)_{ijk}D_{jk}$. Now~$a\odot D$ has trace~$2Da/3$ and squared norm~$(S|a|^2+2|Da|^2)/3$. Subtracting~$2|Da|^2/9$ gives~\eref{cubicnorm}.
\end{proof}

For a list~$\mathsf X$ of tensors of the same rank put
\begin{equation*}
 \operatorname{Gram}(\mathsf X)_{ij}=\langle X_i,X_j\rangle,\qquad
 M[\mathsf X]=M:\operatorname{Gram}(\mathsf X)
              =\sum_{i,j}M_{ij}\langle X_i,X_j\rangle\,.
\end{equation*}
The notation~$M[\mathsf X]_D$ uses~$\langle\cdot,\cdot\rangle_D$. Both contractions are nonnegative for~$M\succeq0$, by writing~$M$ as a sum of positive rank-one forms. Group the products of curvature, pressure and slope by their tensor rank,
\be\label{e.products}
\begin{aligned}
 \mathsf U&=(A^2,Az,x(A+r),Ar,zr,xr,r(A+r),|\xi|^2,\xi\cdot k,S,B_0)\,,\\
 \mathsf V&=(A\xi,Ak,z\xi,x\xi,r\xi,rk,D\xi,Dk,B_1)\,,\\
 \mathsf W&=(AD,zD,xD,rD,(\xi\otimes\xi)^\circ,(\xi\otimes k)^\circ,(D^2)^\circ,B_2)\,.
\end{aligned}
\ee
We retain the full product~$\xi\otimes k$ here. Its skew part contributes to the squared norm in the weighted calculation.

\subsection{Four groups for the weighted test}

The tilt~$\xi$ is the component of~$Tn$ tangent to a level of~$g$. Its interaction with the transverse slope~$k$ is the only one involving the trace-free cubic~$B_3$. We dispose of that interaction by a single square. The strictly positive term will come from the pressure.

The following two lemmas specify everything we need about the coefficients. They depend only on~$s=t/u$. Write~$h=(h_0,h_1)^\top$, $v_h=h_0\xi+h_1k$. Let~$q,h_0,h_1,a_6,a_8,a_9$ be the polynomials and~$L,N_0$ the symmetric two-by-two polynomial matrices defined in Appendix~\ref{s.verification}. Introduce
\be\label{e.remainder}
\begin{aligned}
 \mathcal F(s)={}&L[(\xi,k)]_D+q|B_3|^2+2B_3:\Ha(v_h)+\tfrac{a_6}3\Delta_D\\
 &+rx\big\{N_0[(A+r,r)]+\tfrac23a_8 S+a_9|\xi|^2\big\}\,.
\end{aligned}
\ee

\begin{lemma}\label{l.smallforms}
For~$s>0$ we have~$q,a_6,a_9>0$, $a_8\ge0$ and
\begin{equation*}
 N_0\succ0,\qquad
 \widetilde L=\begin{pmatrix}L&h/3\\h^\top/3&q/3\end{pmatrix}\succ0\,.
\end{equation*}
\end{lemma}

The proof of~\lref{smallforms} in Appendix~\ref{s.verification} uses a two-by-two determinant and three constant matrices of order three. The next identity requires matching the coefficients of the differentiated field with three positive quadratic forms. Different tensor products can produce the same monomial. The total coefficient fixes only their sum. Section~\ref{s.products} describes the resulting freedom.

We adjoin one vector to~$\mathsf V$ to record how much of the quadratic form is available to absorb~$B_3$. Denote by~$\bar h$ the vector of length nine with entries~$h_0,h_1$ at the positions of~$D\xi,Dk$ and zeros elsewhere.

\begin{lemma}[Weighted identity]\label{l.weightedidentity}
There are symmetric polynomial matrices~$U,V,W$ of orders~$11,9,8$ and degrees at most five such that
\be\label{e.weightedidentity}
 u^{-3}\La(Z)=U[\mathsf U]+V[\mathsf V]+W[\mathsf W]+\mathcal F(s)\,.
\ee
For~$s>0$ the matrices~$U,W$ and
\begin{equation*}
 \widetilde V=\begin{pmatrix}V&8\bar h/9\\8\bar h^\top/9&8q/9\end{pmatrix}
\end{equation*}
are positive definite.
\end{lemma}

\begin{proof}[Method of proof]
We record the construction here and carry out its arithmetic in Appendix~\ref{s.verification}. For each of the lists~$\mathsf U,(\mathsf V,\zeta),\mathsf W$, where~$\zeta$ is an auxiliary vector, form two lists of powers of~$s$ times their entries. If~$X$ is the original list, the corresponding quadratic form has the structure
\begin{equation*}
 G_{\rm even}[(s^j X_i)_{i,j}]+sG_{\rm odd}[(s^j X_i)_{i,j}]\,.
\end{equation*}
The two ranges of powers are specified separately in the appendix. The matrices~$G_{\rm even}$ and~$G_{\rm odd}$ are constant. Positive definiteness therefore follows for every~$s>0$ from finitely many rational pivots, provided every entry occurs. The prescribed last column for~$\zeta$ is checked before setting~$\zeta=0$.

The remaining task is polynomial equality. Differentiate before clearing the denominator~$g$ via~$uE=-(2r+g)W_p$. Multiply by~$u^5$ in~\eref{weightedidentity} and substitute~$s=t/u$. The verification compares all coefficients in free coordinates for~$T,B,Z$ and the scalar variables. This is the first computer-assisted step. The decomposition and its signs hold for the entire set of inputs because the computation proves an identity and tests constant matrices.
\end{proof}

\begin{proposition}[The four nonnegative contributions]\label{p.fourgroups}
Set
\begin{equation*}
 V^\circ=V-\frac{8}{9q}\bar h\bar h^\top\,,\qquad
 L^\circ=L-\frac{1}{3q}hh^\top\,.
\end{equation*}
Then~$u^{-3}\La(Z)=\mathcal A+\mathcal B+\mathcal C+\mathcal D$, where
\be\label{e.groups}
\begin{aligned}
 \mathcal A&=U[\mathsf U]&&\text{(scalar curvature)}\,,\\
 \mathcal B&=V^\circ[\mathsf V]+L^\circ[(\xi,k)]_D
      +q\lw B_3+\frac{\Ha(v_h)}q\rw^2 &&\text{(tilt)}\,,\\
 \mathcal C&=W[\mathsf W]+\tfrac{a_6}3\Delta_D&&\text{(transverse curvature)}\,,\\
 \mathcal D&=rx\big\{N_0[(A+r,r)]+\tfrac23a_8 S+a_9|\xi|^2\big\}
      &&\text{(pressure)}\,.
\end{aligned}
\ee
The first three terms are nonnegative and~$\mathcal D>0$.
\end{proposition}

\begin{proof}
Completing the square in~$B_3$ costs exactly
\begin{equation*}
 \frac{|\Ha(v_h)|^2}q=\frac{8}{9q}|Dv_h|^2
       +\frac{1}{3q}\avg{v_h,v_h}_D
\end{equation*}
by~\eref{cubicnorm}. Since~$Dv_h=\bar h^\top\mathsf V$, the two subtractions in~$V^\circ,L^\circ$ account for precisely these two terms. In particular the factors~$8/9$ and~$1/3$ are determined by the trace-free projection. Substitution into~\eref{weightedidentity} now gives~\eref{groups}.

The two corrected matrices are the Schur complements of the last entries of~$\widetilde V,\widetilde L$. They are positive definite by~\lref{weightedidentity} and~\lref{smallforms}. The transverse form is positive semidefinite and~$\Delta_D\ge0$ by~\lref{transverse}. These signs prove the first three inequalities. In the last line~$rx>0$ and the pair~$(A+r,r)$ cannot vanish because~$r>0$. Thus the pressure term alone makes the inequality strict.
\end{proof}

\begin{lemma}[Free slope]\label{l.free}
At every interior point with~$0<t<1$ and for every tangent vector~$Z$,
\begin{equation*}
 \La(Z)\ \ge\ u^2gr^3\,\frac{\det N_0}{(N_0)_{00}}>0\,.
\end{equation*}
\end{lemma}

\begin{proof}
Complete the square in the first entry of the pressure form in~\eref{groups}. Then
\begin{equation*}
 u^{-3}\La(Z)\ge rx N_0[(A+r,r)]\ge xr^3\frac{\det N_0}{(N_0)_{00}}\,.
\end{equation*}
Use~$x=g/u$.
\end{proof}

\subsection{The equal-weight test}

The comparison~\eref{phi} is concave in~$Z$ and tends to~$-\infty$ as~$|Z|\to\infty$. Only its value at the prescribed slope~$Z_0$ matters for the test. To retain a polynomial identity with arbitrary~$Z$, we add a multiple of~$D_Z=b+rE-KZ$. The added term vanishes at~$Z_0$ and changes the quadratic part away from it.

Let~$G_1,G_2,G_3$ be the Gram matrices of~\eref{products}, with the single change that~$(\xi\otimes k)^\circ$ in the third list is replaced by~$(\xi\odot k)^\circ$. Set
\begin{align*}
 G_4={}& S\operatorname{Gram}(\xi,k)-\tfrac43\operatorname{Gram}(D\xi,Dk)\\
       &+\operatorname{diag}\big(\tfrac13\Delta_D,\tfrac53(|\xi|^2|k|^2-(\xi\cdot k)^2)\big)\,,\\
 G_5={}&\operatorname{Gram}(\Ha(\xi),\Ha(k),B_3)\,,\\
 G_6={}&rx\big\{\operatorname{Gram}(A+r,r)+\operatorname{diag}(|\xi|^2,\tfrac23 S)\big\}\,.
\end{align*}
In~$G_4$ the first two terms together form the Gram matrix for~$\langle\cdot,\cdot\rangle_D$. The diagonal correction is nonnegative by~\lref{transverse} and Cauchy--Schwarz. Hence all six matrices are positive semidefinite. In particular~$G_1$ has a strictly positive diagonal entry~$(xr)^2$.

\begin{lemma}[Equal-weight identity]\label{l.equalidentity}
There are a constant~$M>0$, a vector polynomial~$\Lambda$ in the pointwise data and six symmetric matrix polynomials~$C_q(t)$ of degree at most eight such that for every tangent vector~$Z$,
\be\label{e.equalidentity}
 u^2\big\{M\Phi(Z)+\Lambda\cdot D_Z\big\}=\sum_{q=1}^6 C_q(t):G_q\,.
\ee
Each matrix~$C_q(t)$ is positive definite for~$0<t<1$.
\end{lemma}

\begin{proof}[Method of proof]
The construction and checks are in Appendix~\ref{s.verification}. Here there are two computational questions. First, does the multiplier make the coefficient identity exact? This is checked in the same polynomial ring as~\eref{weightedidentity}. Second, does positivity hold for every~$t$ strictly between zero and one? Writing a matrix in the basis~$t^i(1-t)^{n-i}$ gives a sufficient condition. If all coefficient matrices are positive semidefinite and one is positive definite, every interior value is positive definite. We apply a diagonal congruence and subdivide the interval until this criterion succeeds, checking the subdivision points separately. This second computer-assisted argument uses exact rational arithmetic throughout.
\end{proof}

\begin{lemma}[Prescribed slope]\label{l.fixed}
At every interior point with~$0<t<1$ we have~$\Phi(Z_0)>0$.
\end{lemma}

\begin{proof}
If~$G=\sum_j\mu_jv_jv_j^\top$ with~$\mu_j\ge0$ and unit eigenvectors~$v_j$, then~$C:G=\sum_j\mu_jv_j^\top C v_j$ is nonnegative for~$C\succ0$, and is positive if~$G\ne0$. The first summand in~\eref{equalidentity} is therefore positive and the other five are nonnegative. At~$Z=Z_0$ the multiplier term vanishes, leaving~$u^2M\Phi(Z_0)>0$.
\end{proof}

The proofs of~\lref{free} and~\lref{fixed} use the two current divergences only through their pointwise formulas. They therefore apply to any arrays satisfying the same trace, symmetry, scalar and differentiation identities. This observation will allow us to use both inequalities in dimension five.

%% file: products.tex
\section{Why the coefficients can be chosen together}\label{s.products}

The identity~\eref{weightedidentity} fixes the coefficient of~$A^2|\xi|^2$, but this product can be written either as~$A^2\cdot|\xi|^2$ in the scalar list or as~$|A\xi|^2$ in the vector list. A change of the two coefficients by opposite amounts leaves the polynomial unchanged. We describe all such changes and give a criterion for one choice to work in every direction at a fixed speed~$s>0$.

\subsection{Which products can be moved?}

Work with the polynomial identity of~\lref{weightedidentity} in the independent variables of Appendix~\ref{s.verification}, before imposing~$x(2r+g)=1$. After the cubic square in~\pref{fourgroups} the three matrices to be made positive are
\begin{equation*}
 U\,,\qquad V^\circ=V-\frac{8}{9q}\bar h\bar h^\top\,,\qquad W\,.
\end{equation*}
Keep all other terms fixed. The last column of each matrix is determined by the terms containing~$B_0,B_1,B_2$, respectively. Indeed these variables are independent, and their pairings with the other entries of their own list have distinct multidegrees after the change of basis below. The diagonal entries are positive. To see this directly, the quadratic part in~$\widehat B$ of~$u^{-3}\La$ comes from the divergences of~$b,J_0,S_0$ and equals
\begin{equation*}
 \frac{t}{u^3}\big((\beta_b+t\beta_J)|\widehat B|^2
              -t(\beta_J+\beta_S)|\widehat B(n,\cdot,\cdot)|^2\big)\,.
\end{equation*}
The first coefficient exceeds the second because~$\beta_b-t\beta_S>0$, and~$\beta_J+\beta_S>0$ by~\eref{weightedcoeff}. The cubic square removes only the quadratic term in~$B_3$. Take the Schur complement of each last entry, using the full tensor norm even in the third list. These are matrix operations, so the symmetry constraint on~$B_2$ is immaterial.

Write~$Y=|\xi|^2$, $\eta=\xi\cdot k$, $\chi=(A,r,x,z)$ and
$\mathsf R=(r^2,Ar,A^2,rx,Ax,rz,Az)$. Up to invertible changes of basis the remaining lists in~\eref{products} are
\begin{align*}
 \mathsf X_1&=(\mathsf R,Y,\eta,S)\,,\\
 \mathsf X_2&=(A\xi,Ak,r\xi,rk,D\xi,Dk,z\xi,x\xi)\,,\\
 \mathsf X_3&=(AD,rD,zD,xD,(\xi\otimes\xi)^\circ,(\xi\otimes k)^\circ,(D^2)^\circ)\,.
\end{align*}
For a triple of symmetric matrices define~$\mathcal P(G)=\sum_iG_i[\mathsf X_i]$. The remaining coefficient problem is to represent a prescribed polynomial by~$\mathcal P(G)$ with all~$G_i\succ0$.

\begin{lemma}\label{l.productcount}
The map~$\mathcal P$ has rank~$77$ and kernel of dimension~$42$. The scalar list and the other two lists together share the following~$25$ independent products,
\be\label{e.shared}
 \big(Y\mathsf R,\eta\mathsf R,S\mathsf R,Y^2,Y\eta,SY/4,S\eta/4\big)\,.
\ee
\end{lemma}

\begin{proof}
Products within~$\mathsf R$ of degrees~$0,1,2$ in~$(x,z)$ give~$5+2\cdot4+3\cdot3=22$ monomials. The last three entries add~$3\cdot7+6$, giving~$49$ scalar products. The new vector products, grouped by the number of factors of~$D$, are
\begin{align*}
 &(x^2,xz,z^2)Y,\quad(A^2,Ar,r^2)|k|^2\,,\\
 &\chi D(\xi,\xi),\quad\chi D(\xi,k),\quad(A,r)D(k,k)\,,\\
 &|D\xi|^2,\quad D\xi\cdot Dk,\quad |Dk|^2\,.
\end{align*}
These add~$6+10+3=19$. The tensor list adds precisely nine more,
\begin{equation*}
 (x^2,xz,z^2)S,\qquad \chi\tr~D^3,\qquad Y|k|^2,\qquad \tr~D^4\,.
\end{equation*}
Indeed~$M^\circ:N^\circ=M:N-\tr~M\tr~N/4$. In particular, for~$v=\xi,k$,
\begin{align*}
 (\xi\otimes\xi)^\circ:(\xi\otimes v)^\circ&=\tfrac34Y(\xi\cdot v)\,,\\
 D\xi\cdot Dv-(D^2)^\circ:(\xi\otimes v)^\circ&=\tfrac14S(\xi\cdot v)\,.
\end{align*}
The products counted are independent by multidegree except for three comparisons. Parallel and perpendicular vectors separate~$Y|k|^2$ from~$\eta^2$. Choosing~$\xi=v$ along a zero or a nonzero eigenvalue of the same nonzero~$D$ separates~$D\xi\cdot Dv$ from~$S(\xi\cdot v)$. The spectra~$(1,-1,0,0)$ and~$(1,1,-1,-1)$ separate~$\tr~D^4$ from~$S^2$.

The kernel has dimension~$55+36+28-77=42$. The scalar list gives~$55-49=6$ internal relations. Three more come from the two ways of forming each of~$Ar\eta,AD(\xi,k),rD(\xi,k)$ in the vector list. The eight products~$\chi D(\xi,\xi),\chi D(\xi,k)$ give eight further relations between the vector and tensor lists. Each uses a distinct tensor entry. Thus at most~$42-17=25$ independent products can be shared across the two sides. Each product in~\eref{shared} has both representations by the displayed formulas and direct multiplication. They are independent as scalar polynomials, so their exchanges are independent modulo the internal relations.
\end{proof}

\subsection{A simultaneous choice}

Fix any solution~$G^0$ of the coefficient equations, ignoring signs. Call a change~$H\in\ker\mathcal P$ a transfer. Use the pairing~$\langle G,X\rangle=\sum_iG_i:X_i$. A positive semidefinite triple~$X$ respects a transfer if~$\langle H,X\rangle=0$. For instance the first example requires~$(X_1)_{A^2,Y}=(X_2)_{A\xi,A\xi}$. Thus a triple respecting all transfers satisfies the internal relations on each side and assigns the same values to the~$25$ shared products. It need not come from any single choice of geometric data.

\begin{proposition}\label{p.products}
There exists a transfer~$H$ with~$G_i^0+H_i\succ0$ for every~$i$ if and only if
\begin{equation*}
 \langle G^0,X\rangle>0
 \quad\text{whenever}\quad
 X_i\succeq0,\quad \sum_i\tr~X_i=1,\quad X\perp\ker\mathcal P\,.
\end{equation*}
\end{proposition}

\begin{proof}
Necessity follows by pairing with the positive triple. Conversely choose a basis~$H_j$ of the kernel. Map all positive semidefinite triples of total trace one to
\begin{equation*}
 \big((\langle H_j,X\rangle)_j,\langle G^0,X\rangle\big)\,.
\end{equation*}
The image is compact and convex. Add the upward vertical ray to obtain a closed convex set avoiding the origin by hypothesis. Let~$(a,\beta)$ be its nearest point to zero. Differentiating squared distance along segments to any point~$(b,c)$ of this set gives
\begin{equation*}
 a\cdot b+\beta c\ge |a|^2+\beta^2>0\,.
\end{equation*}
The set contains a point~$(0,c)$ with~$c>0$, obtained by normalizing any nonzero triple of Gram matrices of the lists. Hence~$\beta>0$. Taking~$X$ supported on a unit rank-one projection in each block in turn gives
\begin{equation*}
 G_i^0+\sum_j\frac{a_j}{\beta}(H_j)_i
 \succeq \frac{|a|^2+\beta^2}{\beta}I\qquad\text{for every }i\,.
\end{equation*}
The same coefficients work for all three blocks and preserve the identity because~$\mathcal P(H_j)=0$.
\end{proof}

The criterion explains why testing all compatible products would force a simultaneous choice at one speed. It gives no polynomial dependence on~$s$. The exact verification in Appendix~\ref{s.verification} supplies the positive matrices in~\lref{weightedidentity} for all speeds. The criterion leaves that computation in the proof.

%% file: averaging.tex
\section{A finite average in dimension five}\label{s.five}

The tests in dimension five are functions on~$\Omega\subset \mathbb{S}^4$. The boundary computation in~\lref{flux} is unchanged, but the divergence loses a curvature term. For example, $\div b=|B|^2+4w^2$ on~$\mathbb{S}^4$. To account for this loss we introduce a scalar parameter~$z$ and use one extra direction in the local calculation. The unwanted terms then form a polynomial differential expression in~$z$. A positive linear combination of point evaluations annihilates that expression.

\subsection{The two polynomial families}
For~$0\le z\le1$ set
\begin{equation*}
 t_z=t+zg^2\,,\quad u_z=1-t_z\,,\quad g_z=(1-z)g\,,\quad
 e_z=e-zgr\,,\quad \ell_z=p\cdot b-zgw^2\,,\quad q_z=|E|^2+zr^2\,.
\end{equation*}
The geometry, including~$T$, $B$ and~$r$, is always evaluated at the given point of the original link. We use~$\beta_{b,z}$ for~$\beta_b(t_z)$ and the same convention for~$\beta_J,\beta_S$.

\begin{definition}[Weighted family~$B$]\label{d.weightedfive}
Let~$F_{i,z}$ be the coefficients in~\eref{weightedC} with~$(t,u,g)$ replaced by~$(t_z,u_z,g_z)$, leaving~$a,s_R,r,w,\tau$ fixed. Put
\be\label{e.pz}
 P_z=\theta_0(t_z)(w^2+r^2)+\theta_1(t_z)w^2+\theta_2(t_z)(t_z w^2-s_R)
      +\theta_3(|W_p|^2+zg^2r^2)\,.
\ee
Define the vector~$C_z$ and scalar~$D_z$ by multiplying the last two columns below by the first and adding all rows. The last line denotes four rows.
\begin{equation*}
 \begin{array}{c|l|l}
 \text{factor}&\text{vector}&\text{scalar}\\ \hline
 \beta_{b,z}&b&-w^2\\
 \beta_{J,z}&t_z b-B_p R+zgTR&s_R-t_z w^2\\
 \beta_{S,z}&T(B_pp-2zgR)-p\ell_z&-g\ell_z\\
 \beta_P&g(q_zp-2e_zE)&g(gq_z+2re_z)\\
 \beta_X&p(R\cdot E)-Re_z&gR\cdot E\\
 F_{i,z}\ (0\le i\le3)&T^ip&g\one_{\{i=0\}}
 \end{array}
\end{equation*}
\end{definition}

\begin{definition}[Equal-weight family~$A$]\label{d.equalfive}
Here~$P_z=K=w^2+r^2$. In Table~\ref{t.eqcoeff} replace~$(t,u,g)$ by~$(t_z,u_z,g_z)$ and the entire factor~$|W_p|^2$ by~$|W_p|^2+zg^2r^2$. Denote the resulting coefficients by~$\gamma_z,f_{i,z}$. Use the same cubic as in~\eref{cubic}, with the new coefficients and with~$e$ replaced by~$e_z$. Thus
\be\label{e.cubicz}
 \begin{aligned}
 \Pi_z(\xi)&=\sum_{i=0}^3 f_{i,z}\xi^i+\gamma_z\tau+
       \tfrac12 c_*\big(R\cdot E+(\xi+2r)e_z\big)\,,\\
 C_z&=\gamma_z b+\Pi_z(T)p\,,\qquad D_z=g\Pi_z(0)-w^2\gamma_z\,.
 \end{aligned}
\ee
\end{definition}

\begin{lemma}\label{l.polynomial}
The three entries~$(P_z,C_z,D_z)$ have degree at most two for~$B$ and at most five for~$A$. In both cases~$P_z>0$ on the closed link and
\begin{equation*}
 P_z=w^2+H^2\,,\qquad C_z\cdot\nu=HP_z\qquad\text{on }\Gamma\,.
\end{equation*}
\end{lemma}
\begin{proof}
For~$B$ the first row is quadratic, and the next two rows are products of affine functions. Every explicit~$g$ in an~$F_i$ has a coefficient of degree at most one in~$t,u$. For~$A$ the degree follows by adding the exponents of~$t,u$ in each monomial of Table~\ref{t.eqcoeff} and counting one more for a factor~$g$ or~$|W_p|^2$. In~\eref{pz} we can use the original positivity argument.
Since~$t\le t_z\le1$ and~$s_R\le tw^2$, we have~$P_z\ge (\min\theta_0)r^2$. The claim for~$K$ is immediate. Setting~$g=0$ recovers the boundary values of both pairs in~\lref{flux}.
\end{proof}

\subsection{The local calculation}
The next lemma explains the scalar column~$D_z$. Write
\begin{equation*}
 \Ra_\alpha F=\big((2+\alpha)z-1\big)F-2z(1-z)\pt_zF\,,
 \qquad \lambda_\alpha(z)=4-\alpha-(2-\alpha)^2z\,.
\end{equation*}
All spherical derivatives on the original link hold~$z$ fixed.

\begin{lemma}\label{l.transfer}
Let~$0<z<1$. For~$B$ let~$Z$ be arbitrary and~$\alpha\in\R$. For~$A$ let~$Z=-2(b+rE)/(3K)$ and~$\alpha=2/3$. At each interior point,
\be\label{e.transferred}
 0<\La_{P_z,C_z,\lambda_\alpha(z)}(Z)
       +\Ra_\alpha(D_z+\alpha P_z)\,.
\ee
\end{lemma}

\begin{proof}
Write~$h=\sqrt z$ and~$\rho=\sqrt{1-h^2}$. To apply the two pointwise inequalities on a five-dimensional tangent space use the local parametrization~$(h,y)\mapsto(h,\rho y)$ of~$\mathbb{S}^5$. For the two height and pressure functions take~$g'=\rho g(y)$ and~$r'=r(y)/\rho$. Primes in this proof indicate the auxiliary quantities. The construction only uses a neighborhood of the point. In particular no boundary condition or integral on~$\mathbb{S}^5$ is used.

\emph{First derivatives.}
Let~$e_a$, $1\le a\le4$, be a geodesic frame at~$y$ on~$\mathbb{S}^4$. The frame~$e'_0=(-\rho,hy)$, $e'_a=(0,e_a)$ is orthonormal. On scalar functions~$e'_0=-\rho\pt_h$ and~$e'_a=\rho^{-1}e_a$. Projection of the Euclidean derivatives gives, at the point,
\begin{equation*}
 \grad'_0 e'_i=0\,,\qquad
 \grad'_a e'_0=(h/\rho)e'_a\,,\qquad
 \grad'_a e'_b=-(h/\rho)\delta_{ab}e'_0\,.
\end{equation*}
Thus
\begin{equation*}
 p'=(gh,p)\,,\qquad T'=\rho^{-1}(0\oplus T)\,,\qquad
 E'=\rho^{-2}(-hr,E)\,.
\end{equation*}
Indeed the base block of~$\grad' p'$ is~$\rho^{-1}(G+zgI)$ and the extra entry is~$-\rho g$. The mixed terms cancel. Consequently~$\tr~T'=0$ and~$2g'r'=1-(g')^2-|p'|^2$. In particular the local equation and all its differentiated identities hold. Also~$0<|p'|^2=t_z<1$ by~\lref{pressure} and~$z>0$.

\emph{Curvature derivatives.}
Differentiating~$T'$ in this frame yields
\begin{equation*}
 \rho^2 B'_{abc}=B_{abc}\,,\qquad \rho^2 B'_{0ab}=-hT_{ab}\,,\qquad
 B'_{00i}=0\,,
\end{equation*}
and the other placements follow by symmetry. Contraction gives
\begin{align*}
 \rho R'&=(0,R)\,,& \rho w'&=w\,,&\rho^3\tau'&=\tau\,,\\
 \rho^3 b'&=(-hw^2,b)\,,&\rho^2 e'&=e_z\,,&\rho^4|E'|^2&=q_z\,,\\
 \rho^2 B'_{p'}&=\begin{pmatrix}0&-hR^\top\\-hR&B_p-zgT\end{pmatrix}\,.
\end{align*}
For either choice of pair, write~$P',C'$ for the scalar and numerator computed in this frame by~\sref{currents}. We claim
\be\label{e.scaled}
 \rho^2P'=P_z\,,\qquad \rho^3 C'=(hD_z,C_z)\,.
\ee
For~$B$, the formula for~$P'$ follows from~\eref{weightedP} since~$\rho^2(g')^2|E'|^2=|W_p|^2+zg^2r^2$. For the second row of~\dref{weightedfive}, subtract~$\rho^3 B'_{p'}R'$ from~$\rho^3t'b'$. In the third row the base part of~$\rho^2 B'_{p'}p'$ is~$B_pp-2zgR$, and~$\rho^3p'\cdot b'=\ell_z$. The fourth and fifth rows follow from~$E'$ above. Finally~$\rho^{3-i}F_i'=F_{i,z}$ since~$T',r'$ have the factor~$\rho^{-1}$ and~$g'$ has the factor~$\rho$.

For~$A$, one has~$\rho^2|W'_{p'}|^2=|W_p|^2+zg^2r^2$ and~$\rho^{3-i}f_i'=f_{i,z}$. Apply~\eref{cubic} in the primed frame. Since~$\rho^3R'\cdot E'=R\cdot E$ and~$\rho^2e'=e_z$, the primed polynomial satisfies~$\rho^3\Pi'(\xi/\rho)=\Pi_z(\xi)$. It follows that
\begin{equation*}
 \rho^3 C'=\gamma_z(-hw^2,b)+\Pi_z(0\oplus T)(gh,p)
           =(hD_z,C_z)\,.
\end{equation*}
This explains the value at zero in~\eref{cubicz}. The extra direction lies in the kernel of~$T'$.

\emph{Divergence and slope.}
The four base directions in the divergence of~$C'$ give~$\rho^{-4}(\div C_z+4zD_z)$. Differentiating~$\rho^{-3}hD_z$ by~$-\rho\pt_h$ adds~$\rho^{-4}((-3z-\rho^2)D_z-2z\rho^2\pt_zD_z)$. Hence
\begin{align*}
 \rho^4\div' C'&=\div C_z+(2z-1)D_z-2z(1-z)\pt_zD_z\,,\\
 \rho^3\grad' P'&=\big(-2h(P_z+(1-z)\pt_zP_z),\grad P_z\big)\,.
\end{align*}
Take~$Z'=\rho^{-1}(\alpha h,Z)$. Inserting these formulas into~\eref{comparison}, the terms involving~$D_z$ sum to~$\Ra_\alpha D_z$. The remaining zeroth-order and parameter derivative terms equal
\begin{align*}
 &[-4(1-z)+2(\alpha^2-\alpha)z]P_z-2\alpha z(1-z)\pt_zP_z\\
 &\hspace{25mm}=-\lambda_\alpha(z)P_z+\alpha\Ra_\alpha P_z\,.
\end{align*}
Thus the right side of~\eref{transferred} is precisely~$\rho^4\La_{P',C',4}(Z')$ computed in the auxiliary frame. For~$B$ this is positive by~\lref{free}. For~$A$,
\begin{equation*}
 \frac{b'+r'E'}{(w')^2+(r')^2}
  =\rho^{-1}\bigg(-h,\frac{b+rE}{K}\bigg)\,,
\end{equation*}
so~$Z'$ is exactly the logarithmic slope required in~\lref{fixed}. This proves the claim.
\end{proof}

\subsection{Eliminating the scalar column}
We choose the averages so that~$\avg{\Ra_\alpha F}=0$ for every polynomial~$F$ that occurs inside this operator. Testing on~$z^j$ gives the recurrence
\be\label{e.moments}
 \mu_0=1\,,\qquad (2j+2+\alpha)\mu_{j+1}=(2j+1)\mu_j\,,
 \qquad\mu_j=\avg{z^j}\,.
\ee
For~$B$, the best uniform lower bound on~$\lambda_\alpha$ is attained at~$\alpha=3/2$, since
\begin{equation*}
 \min_{0\le z\le1}\lambda_\alpha(z)=3\alpha-\alpha^2
 =\tfrac94-(\alpha-\tfrac32)^2\,.
\end{equation*}
For~$A$ the prescribed slope already fixes~$\alpha=2/3$.

\begin{definition}\label{d.rules}
Let~$\alpha_A=2/3$ and~$\alpha_B=3/2$. For~$i=A,B$ define~$\avg{\cdot}_i$ on polynomials by~\eref{moments} with~$\alpha=\alpha_i$, acting componentwise on vectors. With the corresponding family in each case define
\be\label{e.averaged}
 \bar P_i=\avg{P_z}_i\,,\qquad
 \bar C_i=\avg{C_z}_i\,,\qquad v_i=\bar P_i^{1/3}\,,\qquad
 \mathcal J_i=\bar C_i/v_i\,.
\ee
\end{definition}

For clarity, the coefficients of the field in~\eref{shortpair} are now completely specified. Evaluation at~$z=0$ recovers the dimension-six formula. In dimension five we average the cubic coefficient by coefficient,
\be\label{e.cubicaverage}
 \begin{aligned}
  \gamma^{(6)}&=\gamma\,,&\Pi^{(6)}(\xi)&=\Pi(\xi)\,,\\
  \gamma^{(5)}&=\avg{\gamma_z}_A\,,&\Pi^{(5)}(\xi)&=\avg{\Pi_z(\xi)}_A\,.
 \end{aligned}
\ee
Indeed~$T,p,b,K$ are independent of~$z$. In particular the averaging changes neither the test function nor the degree of the polynomial in~$T$.

\begin{lemma}\label{l.positiveaverage}
For~$i=A,B$ and every polynomial~$F$,
\begin{equation*}
 \avg{F}_i=
 \frac{\displaystyle\int_0^1 F(z)\omega_{\alpha_i}(z)\dd z}
      {\displaystyle\int_0^1\omega_{\alpha_i}(z)\dd z}\,,
 \qquad \omega_\alpha(z)=z^{-1/2}(1-z)^{(\alpha-1)/2}\,.
\end{equation*}
These averages are positive on polynomials strictly positive in~$(0,1)$ and annihilate~$\Ra_{\alpha_i}F$.
\end{lemma}

\begin{proof}
For~$\alpha>-1$ the density is integrable. The exponent of~$1-z$ is~$-1/6$ for test~$A$ and~$1/4$ for test~$B$. Indeed, differentiation gives
\begin{equation*}
 \omega_\alpha\Ra_\alpha F
 =-\frac{\dd}{\dd z}\lb 2z(1-z)\omega_\alpha F\rb\,.
\end{equation*}
The right side integrates to zero since the expression in parentheses vanishes at both ends. Taking~$F=z^j$ shows that integration against~$\omega_\alpha/\int_0^1\omega_\alpha$ has exactly the moments~\eref{moments}. These moments determine the functional on polynomials, and the density is strictly positive in the open interval.
\end{proof}

By~\lref{polynomial} we need only the moments through degree three for~$B$ and six for~$A$. Appendix~\ref{s.verification} gives finite rational sums for both functionals. In particular, evaluating either test requires no integration in~$z$.

\begin{proposition}\label{p.average}
In dimension five the pair~$(v_A,\mathcal J_A)$ in~\eref{averaged} satisfies~\eref{main-flux} and~\eref{main-interior}. The same statements hold for the weighted pair~$(v_B,\mathcal J_B)$ with~$\lambda_{B,5}=9/4$.
\end{proposition}

\begin{proof}
Use~\eref{transferred} with the same~$Z$ for every~$z$. By~\lref{positiveaverage}, averaging preserves strictness and removes the last term. Because the weights are constant, the averages commute with the base derivatives. For~$B$ use~$\lambda_{3/2}(z)=5/2-z/4\ge9/4$. For~$A$ the scalar~$P_z=K$ is constant in~$z$, so
\begin{equation*}
 \avg{\lambda_{2/3}(z)P_z}_A
 =\lb\frac{10}3-\frac{16}9\,\frac38\rb K=\frac83K\,.
\end{equation*}
In both cases we obtain~$\La_{\bar P_i,\bar C_i,\lambda_{i,5}}(Z)>0$. For~$B$ we can now set~$Z=-\grad\log v_B$. For~$A$ this was the choice from the outset. Apply~\lref{operator} and divide the boundary identities of~\lref{polynomial} by~$v_i$.
\end{proof}

\begin{remark}
To evaluate the weighted pair itself, only the moments through degree two enter. Thus one can evaluate~\eref{averaged} for~$B$ at just two nodes. The proof of the sign uses one further moment. The explicit rules are in Appendix~\ref{s.verification}.
\end{remark}

%% file: consequences.tex
\section{Instability and the critical dimension}\label{s.conclusions}

\subsection{The spherical inequality and the cone}

We use the following standard consequence of radial separation. Appendix~\ref{s.variation} includes the proof and constructs the inner variation.

\begin{lemma}\label{l.variation}
Let~$(\Omega,g)$ be a smooth link as in~\dref{link}. If~$v\in C^\infty(\overline\Omega)$ satisfies~$Q_d(v)<0$, there is a smooth inner variation supported in an annulus on which the first variation of~\eref{energy} is zero and the second variation is strictly negative.
\end{lemma}

\begin{proof}[Proof of~\tref{main}]
In dimension six, \eref{shortpair} gives~$v_A=K^{1/3}$ and~$\mathcal J_A=C_0/v_A$ in the notation of~\sref{currents}. Since~$K\ge r^2>0$ by~\lref{pressure}, the pair is smooth up to~$\Gamma$. Lemma~\ref{l.flux} gives~\eref{main-flux}. At~$p\ne0$ we have~$0<t<1$, so~\lref{fixed} and~\eref{phi} give strict inequality in~\eref{main-interior}. In dimension five, $P_z=K$ for test~$A$, so~\eref{averaged} and~\eref{cubicaverage} give precisely~\eref{shortpair}. Apply~\pref{average}.

The set~$\{p=0\}$ has empty interior, since otherwise~$\Delta g=0$ on an open set where~$g>0$. Thus~\eref{main-interior} holds everywhere by continuity and is strict on a nonempty open set. The divergence theorem gives
\begin{align*}
 0&<\int_\Omega\lb \div\mathcal J_A-|\grad v_A|^2-\lambda_{A,d}v_A^2\rb\\
  &=-Q_d(v_A)-(\lambda_{A,d}-c_d)\int_\Omega v_A^2\,.
\end{align*}
Hence~$Q_5(v_A)<-(5/12)\int_\Omega v_A^2$ and~$Q_6(v_A)<0$. Lemma~\ref{l.variation} now gives the required inner variation.
\end{proof}

\begin{remark}[The weighted test~$B$]
In dimension six put~$v_B=P^{1/3}$ and~$\mathcal J_B=C/v_B$ as in~\dref{weighted}. Smoothness follows from~$P\ge(\min\theta_0)r^2>0$. Use~\lref{flux} and evaluate~\lref{free} at~$Z=-\grad\log v_B$. By~\lref{operator} the resulting interior bound has~$\lambda_{B,6}=4$. In dimension five use~\eref{averaged} and~\pref{average} with~$\lambda_{B,5}=9/4$. In both dimensions~$\lambda_{B,d}=c_d$, so the same integration gives~$Q_d(v_B)<0$.
\end{remark}

\subsection{Reduction to a smooth link}
We recall the regularity input precisely. With coefficient one, a nonnegative local minimizer has a locally Lipschitz representative and is harmonic in its positive set. At each free-boundary point every sequence of scales tending to zero has a subsequence of rescalings converging locally uniformly to a nonzero one-homogeneous global minimizer. A half-space limit at one sequence of scales gives a smooth one-sided free boundary near the point, smoothness from the positive side, and unit inward normal derivative. We use these results in the form of~\cite{OpenAI}*{Proposition~2.1}. For Lipschitz regularity, nondegeneracy, compactness and homogeneity see Velichkov~\cite{Velichkov}*{Theorem~3.1 and Propositions~4.1, 6.2 and~9.12}. A half-space blowup gives~$C^{1,\alpha}$ regularity by~\cite{Velichkov}*{Corollary~8.2}. For the higher regularity step see De Silva, Ferrari and Salsa~\cite{DFS}*{Theorem~1.1 and Corollary~1.2}, applied as in~\cite{OpenAI}*{Proposition~2.1}. The versions using nonnegative competitors and arbitrary competitors agree, since replacing a competitor by its positive part preserves a nonnegative trace and cannot increase~\eref{energy}.

We follow the reduction in~\cite{OpenAI}*{Section~2.2}. For translation invariance of blowups away from the origin and minimality of the lower-dimensional factor see also~\cite{Velichkov}*{Lemmas~10.9 and~10.10}.

\begin{lemma}\label{l.reduction}
Suppose~$d\ge3$ and every nonzero one-homogeneous minimizing cone in dimension~$d-1$ is flat. Every nonzero nonflat one-homogeneous global minimizer in dimension~$d$ has a positive component whose spherical section is a nonflat smooth link. A negative variation supported near this component away from the vertex contradicts minimality.
\end{lemma}

\begin{proof}
Use the continuous representative. Its homogeneity holds pointwise by continuity. If~$x_0\ne0$ is a free-boundary point, write~$U_s(x)=U(x_0+sx)/s$. For fixed~$a\in\R$ and~$1+sa>0$, homogeneity gives
\begin{equation*}
 U_s(x+ax_0)=U_{s/(1+sa)}(x)\,.
\end{equation*}
The local Lipschitz estimate and~$U(x_0)=0$ show that the right side differs from~$U_s(x)$ by~$O(s)$ on each compact set. Hence a blowup at~$x_0$ is invariant along~$x_0$. After a rotation it has the form~$V(y,t)=v(y)$.

The factor~$v$ is minimizing in dimension~$d-1$. Indeed, if~$v+\psi$ saved energy~$\delta>0$ in a ball~$B$, with~$\psi\in H^1_0(B)$, extend~$\psi$ by zero. Choose a Lipschitz cutoff~$\eta_L$ equal to one for~$|t|\le L$, zero for~$|t|\ge L+1$, and linear in between. In a ball containing the cylinder of modification, $V+\eta_L(t)\psi(y)$ would have energy difference at most
\begin{equation*}
 -2L\delta+2\int_B\big(|D(v+\psi)|^2+|\psi|^2+1\big)\,.
\end{equation*}
The bound on the two ends follows by convexity of the squared tangential gradient, $|\eta_L'|\le1$ and the bound one on the change of the indicator. This contradicts minimality for large~$L$. The factor is nonzero and one-homogeneous, so the induction hypothesis makes the blowup flat. Regularity applies at~$x_0$.

The free boundary away from zero is conical and hence transverse to the unit sphere. Its local one-sided charts induce smooth charts on the sphere. The spherical positive set is proper, since otherwise integrating~$\Delta g=-mg$ over the sphere gives a contradiction. A finite cover by neighborhoods with connected or empty positive part gives finitely many components with disjoint closures. Each component satisfies~\eref{link} by~\eref{polar} and the unit gradient condition.

If~$T$ vanished on every component, the Euclidean Hessian there would vanish by~\eref{polar}. On each component~$U$ would be linear by homogeneity, and its boundary values and positivity would make the component a whole half-space. Its slope has length one. Two such disjoint open half-spaces would have to be complementary, contrary to disjointness of their spherical closures. Hence~$U$ would be flat. We can therefore choose a component with~$T\not\equiv0$. Its closure has positive angular separation from the others. The collar and flow of~\lref{variation} can be confined to this component and its exterior collar, leaving all other components fixed. The energy decrease contradicts minimality.
\end{proof}

\begin{proof}[Proof of~\cref{dimension}]
The classification through dimension four follows from Jerison and Savin~\cite{JS}*{Theorem~1.1 and Corollary~1.2} and the lower-dimensional results. For completeness, in dimension one a nonnegative homogeneous profile has slopes~$b_+,b_-\ge0$ on the two rays, measured outwards. If both are positive, adding a small positive bump at the origin leaves the positivity measure unchanged and has negative first variation of the Dirichlet integral. With just one positive ray, reflection gives~$U=bx_+$. The competitors~$bR(x-t)_+/(R-t)$ on~$(-R,R)$ have energy~$b^2R^2/(R-t)+R-t$. Stationarity at~$t=0$ gives~$b=1$.

Apply~\lref{reduction} first with~$d=5$ and then with~$d=6$. In each case~\tref{main} excludes the nonflat component. This proves~$d_*\ge7$. The cone of De Silva and Jerison~\cite{DJ}*{Theorem~1.1} gives~$d_*\le7$, proving the corollary.
\end{proof}

%% file: four.tex
\section{Instability in dimension four}\label{s.four}

Jerison and Savin~\cite{JS} proved in their Theorem~1.1 that stable smooth one-phase cones are flat in dimensions at most four. We give a proof in dimension four using the ordinary Hessian norm. The pressure enters through a lower bound for the eigenvalues of~$T$. On a two-dimensional boundary this bound controls the cubic term in the normal derivative of~$w^2$.

\begin{theorem}\label{t.four}
Let~$\Omega\subset \mathbb{S}^3$ be a connected smooth domain with smooth nonempty boundary~$\Gamma$ and inward unit conormal~$N$. Suppose~$g\in C^\infty(\overline\Omega)$ satisfies
\begin{equation*}
 \Delta g=-3g\,,\quad g>0\quad\text{in }\Omega\,,\qquad
 g=0\,,\quad \grad g=N\quad\text{on }\Gamma\,.
\end{equation*}
If~$T=\grad^2g+gI\not\equiv0$, then for every sufficiently small~$\ep>0$ the function~$f_\ep=(|T|^2+\ep)^{1/6}$ satisfies
\begin{equation*}
 Q_4(f_\ep)=\int_\Omega\lb|\grad f_\ep|^2+f_\ep^2\rb-\int_\Gamma H f_\ep^2<0\,.
\end{equation*}
The cone~$U(\varrho y)=\varrho g(y)$, extended by zero, admits a compactly supported inner variation away from the vertex with negative second variation.
\end{theorem}

A related eigenvalue estimate holds for the transformed Alt--Phillips equation in dimension three. On a nonflat component of a classical cone with exponent~$0<\delta<1$, let~$V$ be the transformed one-homogeneous solution of~\sref{pressure-origin}, $\alpha=2\delta/(2-\delta)$ and~$\lambda_m\le\lambda_M$ the two angular eigenvalues of~$D^2V$ at unit radius. Fern\'andez-Real~\cite{FRAP}*{Lemma~5.4 and Proposition~5.5} proves
\begin{equation*}
 \lambda_M+\lambda_m=\alpha\frac{1-|DV|^2}{2V}\,,\qquad
 \lambda_M+(1+\alpha)\lambda_m>0\,.
\end{equation*}
Thus~$\lambda_m>-(1-|DV|^2)/(2V)$ in the positive phase. The deduction divides by~$\alpha$. For the Bernoulli problem, where~$\alpha=0$, we prove the following bound directly in every dimension.

\begin{lemma}\label{l.pressurespectrum}
On~$\overline\Omega$ one has~$T+rI\succeq0$.
\end{lemma}

\begin{proof}
In the positive cone write~$\zeta=DU$, $M=D^2U$ and~$\mu=\lambda_{\min}(M)$. The components of~$\zeta$ and~$M$ are harmonic. At radius one, $\zeta=gy+p$ and~$M=0\oplus T$ in the radial and spherical splitting. The function
\begin{equation*}
 F=|\zeta|^2-2U\mu
\end{equation*}
is homogeneous of degree zero and equals one on the side. If its maximum on the closed link were greater than one, a maximizing point would be an interior local maximum in Euclidean space. Diagonalize~$M$ there in a constant orthonormal frame~$(e_j)$, with eigenvalues~$\mu_1=\mu\le\mu_2\le\cdots$. Put~$a_j=\mu_j-\mu$ and~$d_j=\pt_j M_{11}$ at that point.

For any smooth unit field~$v$ equal to~$e_1$ at the point, the smooth function~$F_v=|\zeta|^2-2U M(v,v)$ touches~$F$ from below, since~$M(v,v)\ge\mu$ and~$U>0$. Hence~$F_v$ has a local maximum there, even if~$\mu$ is multiple. As~$\avg{e_1,\pt_jv}=0$, the first derivative gives
\be\label{e.eigencontact}
 U d_j=a_j\zeta_j\,.
\ee
Choose~$\pt_1v=-\sum_{a_j>0}(d_j/a_j)e_j$ and~$\pt_jv=0$ for~$j\ne1$ by normalizing an affine field. Using~$\pt_1M_{1j}=d_j$, $\Delta M=0$ and~$v\cdot\Delta v=-|Dv|^2$, we obtain
\begin{equation*}
 \Delta\lb M(v,v)\rb
 =4\sum_j d_j(\pt_1v)_j+2\sum_j a_j(\pt_1v)_j^2
 =-2\sum_{a_j>0}\frac{d_j^2}{a_j}\,.
\end{equation*}
Thus
\begin{equation*}
 0\ge\frac12\Delta F_v
 =|M|^2-2\sum_j\zeta_jd_j+2U\sum_{a_j>0}\frac{d_j^2}{a_j}
 =|M|^2\,,
\end{equation*}
where~\eref{eigencontact} also gives~$d_j=0$ if~$a_j=0$. This forces~$M=0$, contradicting~$F>1$ since~$|\zeta|^2=1-2gr<1$ by~\lref{pressure}. We conclude that~$F\le1$. At radius one this is~$-2g\mu\le 2gr$, giving the assertion in the interior and then on the boundary by continuity.
\end{proof}

\begin{lemma}\label{l.fourwall}
For~$w=|T|$ one has~$w^2<6H^2$ on~$\Gamma$. With~$W=w^2+\ep$ and~$f=W^{1/6}$,
\be\label{e.fourwall}
 H f^2-f\pt_\nu f=\frac{H(6H^2-w^2+6\ep)}{6W^{2/3}}>0\qquad\text{on }\Gamma\,.
\ee
\end{lemma}

\begin{proof}
Let~$\kappa_1,\kappa_2$ be the principal curvatures for~$L=\grad_\Gamma N$. Since~$T$ has blocks~$L$ and~$-H$ and~$r=H$ on~$\Gamma$, \lref{pressurespectrum} gives~$\kappa_i\ge-H$. For a unit principal vector~$X$ with curvature~$\kappa$, tangential differentiation of~$TN=-HN$ yields~$B(N,X,X)=B(X,N,X)=-H\kappa-\kappa^2$. Also~$\pt_Nr=-w^2/2$ by~\lref{pressure}. If~$\kappa=-H$, extend~$X$ by parallel transport along the inward normal geodesic. The nonnegative function~$(T+rI)(X,X)$ starts at zero with derivative~$-w^2/2<0$, which is impossible. Thus
\begin{equation*}
 6H^2-w^2=2(\kappa_1+H)(\kappa_2+H)>0\,.
\end{equation*}
Now~$\kappa_1\kappa_2=H^2-w^2/2$ and~$\tau=-3H\kappa_1\kappa_2$. By~\eref{bflux},
\begin{equation*}
 \frac12\pt_\nu(w^2)=\tau+2Hw^2=\frac72Hw^2-3H^3\,.
\end{equation*}
Substitution into~$f\pt_\nu f=W^{-2/3}\pt_\nu(w^2)/6$ proves~\eref{fourwall}.
\end{proof}

This is the boundary estimate needed for the ordinary norm in Jerison and Savin~\cite{JS}*{Section~3}. In our notation their boundary ratio is
\begin{equation*}
 \frac{\pt_\nu w}{Hw}=\frac72-\frac{3H^2}{w^2}<3\qquad\text{on }\Gamma\,.
\end{equation*}
The estimate using only the sum of the principal curvatures gives the upper bound~$7/2$. The strict improvement comes from~\lref{pressurespectrum}. Jerison and Savin~\cite{JS}*{Section~4} instead give the squares of the negative eigenvalues weight four.

\begin{lemma}[Refined Kato inequality]\label{l.fourkato}
In link dimension three, $|b|^2\le 3w^2|B|^2/5$.
\end{lemma}

\begin{proof}
For a unit vector~$\xi$ symmetrize~$\xi\otimes T$ to obtain
\begin{equation*}
 A_{ijk}=\tfrac13(\xi_iT_{jk}+\xi_jT_{ik}+\xi_kT_{ij})\,.
\end{equation*}
The three squares and six cross terms give~$|A|^2=(w^2+2|T\xi|^2)/3$ and tracing gives~$\tr~A=2T\xi/3$. Set~$J(a)_{ijk}=a_i\delta_{jk}+a_j\delta_{ik}+a_k\delta_{ij}$. Since~$\tr~J(a)=5a$ and~$A:J(a)=3\avg{\tr~A,a}$, the orthogonal projection of~$A$ onto the trace-free symmetric tensors is~$A-J(\tr~A)/5$. By~\lref{codazzi}, $B$ belongs to this space, so
\begin{align*}
 |b\cdot\xi|^2=|B:A|^2
 &\le |B|^2\lb |A|^2-\tfrac35|\tr~A|^2\rb
 =|B|^2\lb \tfrac13w^2+\tfrac25|T\xi|^2\rb\,.
\end{align*}
For each eigenvalue~$\ell$ of~$T$ the other two sum to~$-\ell$, so~$w^2\ge\ell^2+\ell^2/2$. Hence~$|T\xi|^2\le 2w^2/3$. Taking the supremum over~$\xi$ gives the result.
\end{proof}

\begin{proof}[Proof of~\tref{four}]
By~\lref{codazzi}, $\Delta(w^2)/2=|B|^2+3w^2$. Where~$w>0$, differentiation gives
\begin{equation*}
 \frac{\Delta(w^{2\alpha})}{w^{2\alpha}}
 =6\alpha+\frac{2\alpha}{w^2}\lb |B|^2-2(1-\alpha)\frac{|b|^2}{w^2}\rb\,.
\end{equation*}
At~$\alpha=1/6$ the first term equals the Hardy coefficient one and the factor~$2(1-\alpha)=5/3$ exactly compensates the constant in~\lref{fourkato}. To include zeros of~$T$, keep~$W=w^2+\ep$ and~$f=W^{1/6}$. The same calculation yields
\begin{equation*}
 3W^{5/6}(\Delta f-f)=|B|^2-\frac{5|b|^2}{3W}-3\ep\ge-3\ep\,.
\end{equation*}
In particular~$f(\Delta f-f)\ge-\ep W^{-2/3}\ge-\ep^{1/3}$. Integrating~$\div(f\grad f)$ and using~\eref{fourwall}, we find
\begin{align*}
 -Q_4(f)
 &=\int_\Gamma (Hf^2-f\pt_\nu f)+\int_\Omega f(\Delta f-f)\\
 &\ge \int_\Gamma\frac{H(6H^2-w^2+6\ep)}{6W^{2/3}}-|\Omega|\ep^{1/3}\,.
\end{align*}
The boundary integrand tends uniformly to a strictly positive function since~$w^2\ge H^2>0$ on the compact boundary. Hence~$Q_4(f)<0$ for sufficiently small~$\ep$. The compactly supported variation follows from~\lref{variation}.
\end{proof}

%% file: variation.tex
\section{From spherical instability to an inner variation}\label{s.variation}

We prove the implication used in~\sref{conclusions} and Appendix~\ref{s.four}. The radial Hardy constant in this argument is the one in the stability criterion of Jerison and Savin~\cite{JS}*{Section~2}. Compare also the passage from Euclidean to spherical stability in~\cite{OpenAI}*{Proposition~3.5 and Corollary~3.6}. Here we start with the strict spherical inequality and construct an inner variation. The cutoff below depends only on the distance to the vertex and serves to give the deformation compact support.

\begin{proof}[Proof of~\lref{variation}]
Let~$\Sigma=\pt\Oa\setminus\{0\}$ be the side of the cone. The radial principal curvature is zero and the remaining ones scale by~$\varrho^{-1}$. Thus~$H_\Sigma=H/\varrho$. Take~$0\ne\eta\in C^\infty_c(\R)$, put~$\beta=(d-2)/2$, and write~$s=\log(\varrho)/L$ for~$L>0$. Define
\begin{equation*}
 \vp(\varrho,y)=\varrho^{-\beta}\eta(s)v(y)\,.
\end{equation*}
Its radial and angular derivatives are~$\varrho^{-\beta-1}(-\beta\eta+L^{-1}\eta')v$ and~$\varrho^{-\beta-1}\eta\grad v$. The radial measure in both terms of the following difference is~$\dd\varrho/\varrho=L\dd s$. Since~$\int\eta\eta'=0$, we obtain
\be\label{e.cutoff}
 \int_{\Oa}|D\vp|^2-\int_\Sigma H_\Sigma\vp^2
 =LQ_d(v)\int_\R \eta^2
   +L^{-1}\int_\Omega v^2\int_\R|\eta'|^2<0
\ee
for~$L$ sufficiently large. Fix such an~$L$.

Choose a bounded annulus whose interior contains the support. In it, extend~$U$ smoothly across~$\Sigma$ from the positive side, using a signed extension~$F$ which is negative in a thin exterior collar. The extension exists by smoothness up to the boundary and~$\pt_N U=1$. Extend~$\vp$ smoothly into this collar and cut it off before its outer edge. By~\eref{polar}, $|DU|\ge g>0$ inside and~$|DU|=1$ on~$\Sigma$. On the compact part of the closed phase in this annulus and a sufficiently narrow collar, $q_\ep=|DF_\ep|$ is therefore bounded below for~$F_\ep=F+\ep\vp$ and small~$|\ep|$.

The smooth velocity field~$V_\ep=-\vp DF_\ep/q_\ep^2$ extends by zero outside the support region. Its flow~$\Psi_\ep$ satisfies
\begin{equation*}
 \frac{\dd}{\dd\ep} F_\ep(\Psi_\ep)
 =(\vp+DF_\ep\cdot V_\ep)(\Psi_\ep)=0\,.
\end{equation*}
Thus the transported positive part agrees with~$(F_\ep)_+$ in the collar and phase, and equals~$U$ elsewhere. On the moving side~$\Sigma_\ep$ the outward velocity is~$\vp/q_\ep$. Write~$\Oa_\ep$ for the moving phase and~$E(\ep)$ for the energy in a containing ball. Transport of the integral and Green's formula give
\begin{align*}
 E'(\ep)&=2\int_{\Oa_\ep}DF_\ep\cdot D\vp
            +\int_{\Sigma_\ep}(q_\ep^2+1)\vp/q_\ep\\
 &=-2\int_{\Oa_\ep}\vp\Delta_{\R^d}F_\ep
            +\int_{\Sigma_\ep}(q_\ep^{-1}-q_\ep)\vp\,.
\end{align*}
Here all differentiated terms are supported in the annulus. Both integrands in the last line vanish at zero. Their derivatives therefore have no contribution from volume or surface Jacobians. On~$\Sigma$, $DU=N$ and~$U_{NN}=-H_\Sigma$ by the tangential trace and harmonicity. The material derivative of the speed is
\begin{equation*}
 \dot q=\pt_N\vp-\vp U_{NN}=\pt_N\vp+H_\Sigma\vp\,.
\end{equation*}
Since the outward derivative is~$-\pt_N$, the two normal terms cancel upon integrating by parts. We conclude that
\begin{align*}
 \tfrac12 E''(0)
 &=-\int_\Oa\vp\Delta_{\R^d}\vp-\int_\Sigma\vp\pt_N\vp-\int_\Sigma H_\Sigma\vp^2\\
 &=\int_\Oa|D\vp|^2-\int_\Sigma H_\Sigma\vp^2<0
\end{align*}
by~\eref{cutoff}. The flow is fixed near both ends of the annulus. In particular it gives a competitor of strictly smaller energy for sufficiently small nonzero~$\ep$.
\end{proof}

%% file: verification.tex
\section{Coefficient formulas and proofs of the algebraic lemmas}\label{s.verification}

This appendix specifies the polynomials and proves the finite comparisons used in~\sref{positive}. The integer tables and the complete verification program are printed in Appendix~\ref{s.data}.

\subsection{The two fields}
The weights in~\eref{weightedP} are
\be\label{e.theta}
 (\theta_0,\theta_1,\theta_2,\theta_3)
 =\tfrac14(2-t+3t^2,3u,14u,6)\,,\qquad u=1-t\,.
\ee
They satisfy the stated sign conditions since~$2-t+3t^2=3(t-1/6)^2+23/12$. In particular~$P\ge23r^2/48$. The normalization in~\eref{weightedC} absorbs a common factor into the coefficients. For~$[i,j]=it+ju$ and~$[i,j,k]=it^2+jtu+ku^2$, take
\be\label{e.weightedcoeff}
\begin{aligned}
 96(\beta_b,\beta_J,\beta_S)&=([36,340,248],[96,520],[-72,256])\,,\\
 96(\beta_P,\beta_X)&=(200,348)\,.
\end{aligned}
\ee
In particular~$96(\beta_J+\beta_S)=24t+776u$ and~$96(\beta_b-t\beta_S)=[108,84,248]$. These give the two signs used in~\sref{products}. The remaining four coefficients, with the same common denominator, are
\begin{align*}
 96F_3={}&[146,348,-97]\,,\\
 96F_2={}&[325,-939]a+[410,473,-3]r+[1825,1148]g\,,\\
 96F_1={}&[238,309,84]w^2+[492,395]s_R+[1845,1525]ar+1258ag\\
        &+[581,857,1]r^2+[1018,1276]rg\,,\\
 96F_0={}&[204,573,235]\tau+[-77,272]aw^2-374as_R+[305,1229,565]rw^2\\
        &-[1037,1464]rs_R-[345,155]gw^2-1039gs_R-[144,23,77]r^3-[152,39]gr^2\,.
\end{align*}

For the equal-weight current use~$c_*=10731/4096$. For each coefficient~$h$ in Table~\ref{t.eqcoeff}, sum the products~$M q(t,u)$ over its group of rows and divide by~$8192$.

\begin{table}[htbp]
\centering
\caption{Coefficients in~\eref{equalC}. Each group gives~$8192h=\sum Mq(t,u)$.}\label{t.eqcoeff}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}cll@{}}
\hline
$h$&$M$&$q(t,u)$\\
\hline
$\gamma$&$1$&$12054+15496u+40638tu^3+22836t^2u^3+4776t^4u-3582t^5$\\
\hline
$c_*$&$1$&$21462$\\
\hline
$f_3$&$1$&$12904t+22078tu^4-30542t^2u^3+129906t^3u^2$\\
\hline
$f_2$&$a$&$98728t^3$\\
&$r$&$47720t+55890tu^3+147668t^2u^3-92038t^3u^2$\\
&$g$&$140362u+309454tu+72828t^3u-14591t^4$\\
\hline
$f_1$&$w^2$&$336+10434t+35680tu+21504t^2u$\\
&$s_R$&$-25648+54480t^4$\\
&$a^2$&$151146t^2u$\\
&$ar$&$173398$\\
&$ag$&$-99622u+151072t^2$\\
&$r^2$&$28+117182tu+22032t^2u^3+329330t^4u$\\
&$rg$&$213452u+64184u^3-376656t^2u^2+172890t^3u$\\
&$|W_p|^2$&$66870+176068t^2u^2+154590t^4$\\
\hline
$f_0$&$j$&$46796u+16316tu^3-108568t^3$\\
&$aw^2$&$8862+86778tu^3-35278t^2u^2$\\
&$as_R$&$83768t^2u-47398t^3$\\
&$rw^2$&$28384+69238u+45492tu^3+64028t^2u^3+39726t^4u$\\
&$rs_R$&$-161718-149486tu^3+299546t^3u$\\
&$gw^2$&$-7864-1684t+15370tu^3-54684t^2u$\\
&$gs_R$&$-75348-357300u^2$\\
&$a^3$&$-70382u$\\
&$a^2r$&$-77912t^2$\\
&$a^2g$&$-55764$\\
&$ar^2$&$-39768u$\\
&$arg$&$-88886t$\\
&$r^3$&$-5154-7956u+40668t^3u+50106t^4u$\\
&$r^2g$&$-6698-89652t^2u^2-54778t^4$\\
\hline
\end{tabular}
\end{table}

\subsection{Checking the boundary identities}
We check the relations in~\lref{flux}. For the weighted numerator multiplied by~$96$ the three derivative coefficients contribute~$204\tau+240Hw^2$. At~$a=-H$, $s_R=H^2$, one has
\be\label{e.endpointcheck}
 \begin{aligned}
 96F_3&=146\,,&96F_2&=85H\,,\\
 96F_1&=238w^2-772H^2\,,&96F_0&=204\tau+382Hw^2-807H^3\,.
 \end{aligned}
\ee
Hence~$96\mathfrak b(F)=-204\tau-144Hw^2+96H^3$, giving the required flux.

For~\eref{equalC}, the normal component of~$b+\tau p$ is~$2Hw^2$. Setting~$j=-H^3$ and~$W_p=0$ in Table~\ref{t.eqcoeff}, the coefficients of~$Hw^2$ and~$H^3$ in~$8192 C_0\cdot\nu$ are respectively
\begin{align*}
 &2(8472)+10770+8862-28384=8192\,,\\
 &12904+98728-47720+28832-173398+28\\
 &\qquad{}-47398+77912-108568+161718+5154=8192\,.
\end{align*}

\subsection{Polynomial coordinates}

We verify two polynomial identities before specialization to geometric data. We describe the common coordinates and the order of differentiation and substitution. Appendix~\ref{s.data} gives the integer inputs and the program for the finite checks.

Choose a frame with~$n=e_0$. Take as independent variables
\begin{equation*}
 f,\ x,\ r,\qquad \widehat Z=Z/f\in\R^5,\qquad
 T\in\operatorname{Sym}^2_0(\R^5),\qquad
 \widehat B\in\operatorname{Sym}^3_0(\R^5)\,.
\end{equation*}
The subscript denotes zero trace. Use entries with nondecreasing indices, ordered lexicographically, omitting~$T_{44}$ and~$\widehat B_{00j}$ for~$0\le j\le4$. Extend by symmetry and recover the missing entries by
\begin{equation*}
 T_{44}=-\sum_{i=0}^3T_{ii},\qquad
 \widehat B_{00j}=-\sum_{i=1}^4\widehat B_{iij}\,.
\end{equation*}
Every term on the right is already specified. This parametrizes all the required tensors by~$3+5+14+30=52$ real coordinates. Changing the transverse basis preserves the inner products within each list of~\eref{products}.

Set~$t=f^2$, $u=1-t$, $g=ux$, $p=fe_0$, $B=f\widehat B$ and~$Z=f\widehat Z$. In the polynomial ring put
\begin{equation*}
 y=2r+g,\qquad Q=xy,\qquad \bar E=-yW_p,\qquad \bar e=p\cdot\bar E\,.
\end{equation*}
On geometric data~$gy=u$, so~$Q=1$ and~$\bar E=uE$. We keep~$Q$ as a polynomial in the independent variables. We first differentiate the original expressions, then insert factors of~$Q$ in the indicated terms. This keeps the degrees of the two sides aligned.

Represent a scalar~$h$ and its scaled gradient by~$(h,h')$, where~$h'=u\grad h$ on geometric data. The product rule reads
\begin{equation*}
 (h,h')(j,j')=(hj,hj'+jh')\,.
\end{equation*}
Use the derivatives from~\sref{currents} with~$r'=\bar E$, $g'=uQp$ for explicit factors of~$g$, and~$t'=2u(T-gI)p$, $u'=-t'$. For instance the contribution of~$hY$ to~$u^2(\div C+C\cdot Z)$ is
\be\label{e.productrule}
 u^2h(\div Y+Y\cdot Z)+u h'\cdot Y\,.
\ee
The pair~$(g,uQp)$ prescribes a value for a differentiated factor. No derivative of~$Q$ occurs.

\subsection{Small forms for the weighted test}

Only the pressure term will be needed for strictness. The remaining terms must control the cubic~$B_3$, which enters the divergence both linearly and quadratically. We record the small matrices that measure these interactions. In this subsection write~$(c_0,\ldots,c_m)_s=\sum_{i=0}^m c_i s^i$. Put
\begin{align*}
 q&=s(62,215,33)_s/24\,,\\
 h_0&=s(23,-298,-594)_s/192\,,\qquad h_1=s(122,455,81)_s/48\,,\\
 a_6&=(357,170,-33,558)_s/100\,,\\
 a_8&=3s(4s-3)^2/512\,,\qquad a_9=\big(24s(5-3s)^2+s^4\big)/32\,.
\end{align*}
Let~$L,N_0$ be the symmetric matrices of order two given by
\begin{align*}
 L_{00}&=(11,34,19,47)_s/4\,,\\
 L_{01}&=(0,8,1,-6)_s/2\,,\qquad L_{11}=(0,5,20,4)_s/2\,,\\
 (N_0)_{00}&=(1/512,21/2,52,43,1/16)_s\,,\\
 (N_0)_{01}&=(7/3072,-1067/128,-171/8,-477/128)_s\,,\\
 (N_0)_{11}&=(1/256,51/8,71/18,55/192)_s\,.
\end{align*}

\begin{proof}[Proof of~\lref{smallforms}]
The scalar signs follow from the displayed expressions and~$170-33s+558s^2>0$. Since~$(N_0)_{00}>0$, it suffices to check the determinant. On expanding
\begin{equation*}
 98722\det N_0-s(95-1165s+1555s^2-42s^3)^2
\end{equation*}
we obtain, in increasing degree, the positive coefficients
\begin{equation*}
 \begin{array}{cccc}
 \frac{1135303}{4718592}&\frac{366541}{98304}&\frac{304507}{73728}&\frac{1491785}{98304}\\[3pt]
 \frac{22288555}{36864}&\frac{25086661}{2304}&\frac{563231}{73728}&\frac{5351}{1536}\,.
 \end{array}
\end{equation*}

Write~$3\widetilde L=\sum_{j=0}^3s^jK_j$ and let~$E_{00}$ be the projection onto the first coordinate. Since~$K_0=(33/4)E_{00}$, completing one scalar square gives
\begin{equation*}
 3\widetilde L=\big(\tfrac{25}4+2(1-s)^2\big)E_{00}
  +s(K_1+4E_{00})+s^2(K_2-2E_{00})+s^3K_3\,.
\end{equation*}
The three matrices multiplying positive powers of~$s$ have positive last diagonal entries. Their other trailing principal minors are
\begin{equation*}
 \begin{array}{c|ccc}
 &K_1+4E_{00}&K_2-2E_{00}&K_3\\\hline
 \text{order two}&7439/576&412175/2304&1383/256\\
 \text{order three}&1193665/73728&18938015/9216&118377/1024\,.
 \end{array}
\end{equation*}
Sylvester's criterion in reverse order proves the assertion.
\end{proof}

\subsection{Construction and verification of the weighted identity}
\begin{proof}[Proof of~\lref{weightedidentity}]
\emph{Construction of the matrices.}
For each list~$\mathsf X$ among~$\mathsf U$, $(\mathsf V,\zeta)$ and~$\mathsf W$, where~$\zeta$ is the additional vector, use the following lower and upper bounds for powers of~$\sqrt s$.
\begin{equation*}
\begin{array}{c|c|c}
 \mathsf X &\ell&b\\\hline
 \mathsf U&(0,1,0,0,1,0,1,0,1,0,1)&(3,3,3,3,3,2,5,3,3,3,3)\\
 (\mathsf V,\zeta)&(0,1,1,0,0,1,0,1,1,1)&(3,3,3,3,5,3,3,3,3,3)\\
 \mathsf W&(0,1,0,0,0,1,0,1)&(3,3,2,3,3,3,3,3)
\end{array}
\end{equation*}
For each parity~$e=0,1$ order the pairs~$(i,k)$ with~$\ell_i\le k\le b_i$ and~$k\equiv e\bmod 2$ lexicographically. Write~$\mathsf X_e=(s^{k/2}X_i)_{(i,k)}$. For each row read the two integer matrices~$G_e$ and positive denominators~$d_e$ of Appendix~\ref{s.data}. They define~$U,\widetilde V,W$, in that order, by the rule
\begin{equation*}
 M[\mathsf X]=d_0^{-1}G_0[\mathsf X_0]+d_1^{-1}G_1[\mathsf X_1]\,.
\end{equation*}
The coefficient of~$\langle X_i,X_j\rangle$ in the ordered sum receives~$(G_e)_{(i,k),(j,l)}s^{(k+l)/2}/d_e$ from each pair of positions of equal parity. Thus the powers of~$s$ are integers between zero and five.

\emph{Matrix checks.}
For every integer matrix we read its lower triangle in row order, reflect it, and test positive definiteness by the recursion
\be\label{e.pivot}
 \begin{pmatrix}p&b^\top\\b&A\end{pmatrix}\succ0
 \quad\Longleftrightarrow\quad p>0\quad\text{and}\quad A-bb^\top/p\succ0\,.
\ee
Indeed the square removed is~$p(x+b^\top y/p)^2$ on an input~$(x,y)$. The empty matrix passes. The six orders are~$(18,22)$, $(15,21)$ and~$(13,15)$. The rational recursion gives~$104$ positive pivots. For~$s>0$ every component appears with a nonzero factor in at least one list, giving the asserted positive definiteness. The leading block of order nine of the second polynomial matrix is~$V$. The last column of the full matrix is checked in each degree from zero to five. Its only nonzero entries, numbering from zero, are~$8h_0/9$, $8h_1/9$ and~$8q/9$ in rows~$6,7,9$. This yields the required form of~$\widetilde V$.

\emph{Matching the divergence.}
Construct a polynomial~$L_{\rm alg}$ representing~$u^2\La(Z)$. Apply~\eref{productrule} to the terms in~\eref{weightedC} along~$b,J_0,S_0,T^2R,TR,R,p$, using the coefficients of Appendix~\ref{s.verification} with their common denominator~$96$. In the first three divergences multiply the terms~$5w^2$, $5(tw^2-s_R)$ and~$-tw^2$, respectively, by~$Q$. For the scalar~$P$ use the expansion
\begin{equation*}
 96P=[96,480,120]w^2+[144,-192]s_R+288ra+[240,216,48]r^2
\end{equation*}
and add~$u^2P(2|Z|^2-4Q)+uP'\cdot Z$. For the pressure terms replace~$uP_0$, $u^2\div P_0$, $uX$ and~$u\div X$, respectively, by
\begin{align*}
 V_p&=\bar E(p\cdot W_p)+W_p\bar e-p(W_p\cdot\bar E)\,,\\
 D_p&=t|\bar E|^2+2\bar e^2-3Qu^2|W_p|^2
       +2u W_p\cdot T\bar E+2u\bar e(w^2-5rg)\,,\\
 V_x&=p(R\cdot\bar E)-R\bar e\,,\\
 D_x&=B(p,p,\bar E)-5gR\cdot\bar E-w^2\bar e\,.
\end{align*}
Their contribution is
\begin{equation*}
 \tfrac{200}{96}(D_p+uV_p\cdot Z)+\tfrac{348}{96}u(D_x+V_x\cdot Z)\,.
\end{equation*}
On setting~$Q=1$, $\bar E=uE$ and~$W_p=-gE$, these expressions agree term by term with the divergence formulas of~\sref{currents}.

To compare polynomials, set~$\zeta=0$ and homogenize only the explicit powers of~$s$ by
\begin{equation*}
 \mathfrak C\lb\sum_{i=0}^5c_is^i\rb=\sum_{i=0}^5c_it^iu^{5-i}\,.
\end{equation*}
The exact calculation in Appendix~\ref{s.data} expands the two sides of
\begin{equation*}
 L_{\rm alg}=\mathfrak C\big(U[\mathsf U]+V[\mathsf V]+W[\mathsf W]+\mathcal F\big)
\end{equation*}
in the~$52$ coordinates above. It collects equal monomials by adding rational coefficients. Each side has~$6645$ nonzero coefficients and every coefficient of the difference is zero. For geometric data the left side is~$u^2\La(Z)$ and the right side is~$u^5$ times the expression in parentheses at~$s=t/u$. Division by~$u^5$ proves~\eref{weightedidentity}.
\end{proof}

\subsection{The multiplier and the interval test}
\begin{proof}[Proof of~\lref{equalidentity}]
Read the second table of Appendix~\ref{s.data} in the following order. The first integer is the positive scale~$M=4423680000$. For
\begin{equation*}
 (X_j)=(R,ap,rp,gp,Z,(p\cdot Z)p),\qquad (m_j)=(4,3,4,3,4,3)\,,
\end{equation*}
read the next~$27$ integers~$\lambda_{ji}$ in the displayed order of~$j$, and for each~$j$ in increasing order~$0\le i\le m_j$. Define
\begin{equation*}
 \Lambda=\sum_{j=1}^6\sum_{i=0}^{m_j}\lambda_{ji}t^{m_j-i}u^iX_j\,.
\end{equation*}
The remaining integers give six blocks of symmetric matrices, of orders~$11,9,8,2,3,2$. Within block~$q$ read the lower triangles of~$C_{qi}$ by rows for~$i=0,\ldots,8$, and put
\begin{equation*}
 C_q(t)=\sum_{i=0}^8 C_{qi}t^iu^{8-i}\,.
\end{equation*}

\emph{Matching the divergence.}
Use the same~$52$ coordinates as before. Starting with~\eref{equalC}, apply~\eref{productrule} with~$-2Z/3$ in place of~$Z$. For the term along~$b+\tau p$ take its divergence to be~$|B|^2+5Qw^2+3c\cdot p-5g\tau$. For~$u\mathcal S$ and~$u^2\div\mathcal S$ use, respectively,
\begin{align*}
 &\tfrac12\big((W_p\cdot\bar E)p+\bar e W_p\big)\,,\\
 &t|\bar E|^2+2\bar e^2+\tfrac92Qu^2|W_p|^2+2uW_p\cdot T\bar E\\
 &\hspace{16mm}+\tfrac32uB(p,p,\bar E)+\tfrac12u\bar e(w^2-5rg)\,.
\end{align*}
For each scalar coefficient~$h(t,u)$ use~$h'=(\pt_t h-\pt_u h)t'$ in the product rule. The scalar contribution to~$u^2\Phi$ is~$-u^2K(4Q+4|Z|^2/9)$. Finally the multiplier contributes
\begin{equation*}
 u\Lambda\cdot\big(u(b-KZ)+r\bar E\big)\,.
\end{equation*}
All these replacements agree with the differentiated expressions on setting~$Q=1$ and~$\bar E=uE$. The polynomial expansion in Appendix~\ref{s.data} yields~$9871$ nonzero coefficients on either side, with zero difference in every coefficient. This establishes~\eref{equalidentity}.

\emph{Positivity on the open interval.}
Fix a block~$q$. Write~$\epsilon_a=1$ if~$(C_{q8})_{aa}\ne0$ and~$\epsilon_a=0$ otherwise. Congruence by~$\operatorname{diag}(u^{\epsilon_a})$ preserves positive definiteness on the open interval. To write the resulting matrix as~$P(t)=\sum_{i=0}^{10}P_i t^i(1-t)^{10-i}$, multiply its~$(a,b)$ entry by~$(t+u)^{2-\epsilon_a-\epsilon_b}=1$. Thus
\begin{equation*}
 (P_k)_{ab}=\sum_{i=0}^8\binom{2-\epsilon_a-\epsilon_b}{k-i}(C_{qi})_{ab}\,,
\end{equation*}
with binomial coefficients outside their range interpreted as zero.

For each~$P_i$ delete its zero rows and the corresponding columns and test the resulting matrix by~\eref{pivot}. If all tests pass and at least one matrix has no zero rows, the original matrices are positive semidefinite and one is positive definite. All weights are strictly positive inside the interval, proving the sign there.

Otherwise subdivide at~$1/2$. The coefficients of~$2^{10}P(t/2)$ in the same basis are
\begin{equation*}
 L_j=2^{10-j}\sum_{i=0}^j\binom{10-i}{j-i}P_i\,,
\end{equation*}
as follows by expanding~$(2-t)^{10-i}=(t+2(1-t))^{10-i}$. Reversing the coefficient list before this operation gives~$2^{10}P(1-t/2)$ on the other half. Test~$L_{10}=2^{10}P(1/2)$ separately by~\eref{pivot}. The two open halves together with this point exhaust the original open interval, so induction on the subdivision tree proves the sign. Exact rational elimination gives
\begin{equation*}
 \begin{array}{c|rrrrrr}
 q&1&2&3&4&5&6\\\hline
 \text{terminal intervals}&47&67&48&2&19&14\\
 \text{maximum depth}&11&7&9&1&6&6
 \end{array}
\end{equation*}
with all midpoint and terminal tests successful.
\end{proof}

\subsection{Rational formulas for the averages}\label{s.finite}
The two averages of~\dref{rules} have the following exact formulas on the required polynomial spaces.
\begin{align*}
 \avg{F}_B&=\frac{90F(0)+125F(2/5)+16F(1)}{231}\,,\\
 \avg{F}_A&=\frac{1}{242060}\sum_{i=1}^7 n_i F(z_i)\,,\\[-1mm]
 &\hspace{-5mm}\begin{array}{c|rrrrrrr}
 8z_i&0&1&2&4&6&7&8\\ \hline
 n_i&40690&64624&22512&57715&18256&29968&8295
 \end{array}
\end{align*}
The moments through degree three for~$B$ are~$1,2/7,12/77,8/77$. Through degree six for~$A$ they are
\begin{equation*}
 1,\quad\frac38,\quad\frac{27}{112},\quad\frac{81}{448},\quad
 \frac{243}{1664},\quad\frac{6561}{53248},\quad\frac{216513}{2023424}\,.
\end{equation*}
Direct summation of the indicated powers at the nodes gives these two lists. Each starts with one and satisfies~\eref{moments}. The formulas therefore agree with~\dref{rules} on all polynomials through the stated degrees. At~$z=1$ we evaluate only the polynomial coefficients. For a polynomial~$F$ of degree at most two one may use the shorter formula
\begin{equation*}
 \avg{F}_B=\frac{10F(0)+11F(6/11)}{21}\,.
\end{equation*}
Indeed the two sides agree on~$1,z,z^2$, so this rule suffices for~$P_z,C_z$ of the weighted test.

%% file: arithmetic.tex
\section{Reproduction of the finite checks}\label{s.data}

\subsection{What is checked}
The Lean names \texttt{testB} and \texttt{testA} correspond respectively to the equal-weight test~$A$ and the weighted test~$B$ in this article. We write~$w=|T|$. The assignment \texttt{w=dot(T,T)} in \texttt{verify.py} and the argument \texttt{w} in \texttt{CubicField.lean} represent the squared norm~$w^2=T:T$.

The proof uses the computer at two points. For~\lref{weightedidentity}, the program checks equality of two polynomials, the fixed last column in the vector form and positivity of the six constant matrices. For~\lref{equalidentity}, it checks a different polynomial identity, including the multiplier, and the six interval tests. The tables below specify rational coefficients exactly. All divisions in the sign tests are performed over the rationals. The code also checks the two boundary coefficients of the equal-weight field.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\hline
 & Weighted ($B$) & Equal weights ($A$)\\ \hline
Free coordinates & 52 & 52\\
Nonzero monomials on each side & 6645 & 9871\\
Nonzero monomials in the difference & 0 & 0\\
Integers in the input file & 998 & 1459\\ \hline
\end{tabular}
\end{center}
It is the equality of the coefficient maps that is decisive. Equal counts alone would say nothing about equality of the two polynomials. The calculations do not involve fitting coefficients to sample cones or rounding eigenvalues.

\subsection{Scope of the formal verification}
The accompanying Lean development uses Lean~4.36.0 and the geometry and dimension reduction library of~\cite{Formal}. The two polynomial comparisons are proved over free inputs and related to the differentiated tests. The interval signs use kernel evaluation. Four polynomial equalities, a derivative check and an identity for each pair, use native evaluation. Thus the checks of those equalities also rely on Lean's compiler and native evaluator. The Python calculation below gives an independent replay.

The supplement \texttt{CubicField.lean} verifies the shorter formulas~\eref{cubic} and~\eref{cubicz} directly against the original definitions of the field and its extra component. These three equalities use only~$gE=-Tp-rp$ and inner product algebra. They require no sign check or division by~$g$.

The assembled spherical theorems apply to a hypothetical minimizing cone with isolated singularity at the origin and a nonflat positive component. They give both flux identities and both strict integral inequalities, with the flux term written as the integral of the divergence. The dimension-five proof uses the finite rules of Appendix~\ref{s.verification}. The classification uses the library's spherical stability bound, dimension reduction and lower-dimensional results. The argument for arbitrary smooth links, the explicit inner variation, the coefficient criterion of~\sref{products} and the independent proof in Appendix~\ref{s.four} are given here in ordinary mathematics. The dimension-seven example is taken from~\cite{DJ}.

\raggedbottom
\subsection{Verification program}
Save the following listing as \texttt{verify.py} next to the two files printed below. Run \texttt{python verify.py} with Python~3, NumPy and SymPy, leaving assertions enabled. In the coefficient calculations the arrays contain exact symbolic or rational entries. An assertion failure stops the verification.
\begingroup
\fontsize{9}{10.7}\selectfont
\begin{verbatim}
from pathlib import Path
from math import comb
from itertools import combinations_with_replacement as tuples
from sympy.polys.rings import ring
from sympy.polys.domains import QQ
from fractions import Fraction as F
from itertools import permutations
import numpy as np
if not __debug__: raise RuntimeError("Enable assertions")
def vec(*a): return np.array(a,dtype=object)
def eye(n): return np.eye(n,dtype=object)
def dot(A,B): return (A*B).sum()
def tf(A): return A-F(1,len(A))*eye(len(A))*A.trace()
outer=np.multiply.outer
def sym(v,D):
    Q=outer(v,D)
    return Q+Q.transpose(1,2,0)+Q.transpose(2,0,1)
col=vec

def inputs():
    P,*symbols=ring('f,x,r,z0:5,a0:14,b0:30',QQ)
    it=iter(symbols)
    f,x,r=next(it),next(it),next(it)
    Z=vec(*(next(it) for _ in range(5)))
    T=np.zeros((5,5),dtype=object)
    for i,j in tuples(range(5),2):
        if (i,j)!=(4,4):T[i,j]=T[j,i]=next(it)
    T[4,4]=-T.trace()
    B=np.zeros((5,5,5),dtype=object)
    for h in tuples(range(5),3):
        if h[:2]!=(0,0):
            v=next(it)
            for q in permutations(h):B[q]=v
    for i in range(5):
        v=-sum(B[j,j,i] for j in range(1,5))
        for q in permutations((0,0,i)):B[q]=v
    assert next(it,None) is None
    assert not T.trace() and not B.trace().any()
    return f,(T,Z,x,r,B)

def integers(name):
    return iter(map(int,Path(__file__).with_name(name).read_text().split()))

def lower(it,n):
    M=np.zeros((n,n),dtype=object)
    for i in range(n):
        for j in range(i+1):M[i,j]=M[j,i]=next(it)
    return M

def pd(A):
    S=[[F(x) for x in row] for row in A]
    while S:
        p=S[0][0]
        if p<=0:return False
        S=[[x-row[0]*y/p for x,y in zip(row[1:],S[0][1:])] for row in S[1:]]
    return True

class Jet:
    def __init__(self,v,d): self.v,self.d=v,d
    def __add__(self,Y):
        if isinstance(Y,Jet): return Jet(self.v+Y.v,self.d+Y.d)
        return Jet(self.v+Y,self.d)
    __radd__=__add__
    def __mul__(self,Y):
        if isinstance(Y,Jet): return Jet(self.v*Y.v,Y.d*self.v+self.d*Y.v)
        return Jet(self.v*Y,self.d*Y)
    __rmul__=__mul__
    def __sub__(self,Y): return self+(-1)*Y
    def __rsub__(self,Y): return Y+(-1)*self

def target(row,f):
    # Compute 96 u^2 L from the geometric product rules.
    T,Z,x,r,B=row
    p=vec(f,0,0,0,0)
    Z=Z*f
    B=B*f
    t=f*f
    u=1-t
    g=u*x
    y=2*r+g
    Q=x*y
    G=T-eye(5)*g
    R=T@p
    W=R+p*r
    E=-W*y
    e=p@E
    U=T@R
    T2=T@T
    Bp=B@p
    w=dot(T,T)
    tau=dot(T,T2)
    b=(B*T).sum((1,2))
    c=(B*T2).sum((1,2))
    dt=2*G@p
    J=b*t-Bp@R
    S=T@(Bp@p)-p*(p@b)
    dj=t*dot(B,B)-dot(Bp,Bp)+Q*(5*t*w-5*(R@R))+b@R-g*(b@p)-c@p
    ds=-Q*t*w+2*(c@p)+4*g*(b@p)-b@R-dot(Bp,Bp)
    pr=E*(p@W)+W*e-p*(W@E)
    dp=t*(E@E)+2*e*e-3*Q*u*u*(W@W)+2*u*(W@T@E)+2*u*e*(w-5*r*g)
    X=p*(R@E)-R*e
    dx=(Bp@p)@E-5*g*(R@E)-w*e
    h=Jet(t,dt*u)
    l=1-h
    def L(a,b): return a*h+b*l
    def M(a,b,c): return L(a,b)*h+c*l*l
    A=Jet(p@R,(Bp@p+2*G@R)*u)
    D=Jet(w,2*b*u)
    V=Jet(R@R,2*((Bp+G@T)@R)*u)
    H=Jet(tau,3*c*u)
    m=Jet(r,E)
    n=Jet(g,p*u*Q)
    P=M(96,480,120)*D+L(144,-192)*V+288*m*A+M(240,216,48)*m*m
    val=u*u*P.v*(2*(Z@Z)-4*Q)+u*(P.d@Z)
    val+=200*(dp+u*(pr@Z))+348*u*(dx+X@Z)
    F3=M(146,348,-97)
    F2=L(325,-939)*A+M(410,473,-3)*m+L(1825,1148)*n
    F1=(M(238,309,84)*D+L(492,395)*V+L(1845,1525)*A*m+1258*A*n
        +M(581,857,1)*m*m+L(1018,1276)*m*n)
    F0=(M(204,573,235)*H+L(-77,272)*A*D-374*A*V+M(305,1229,565)*m*D
        -L(1037,1464)*m*V-L(345,155)*n*D-1039*n*V
        -M(144,23,77)*m*m*m-L(152,39)*n*m*m)
    for coeff,direction,div in [
        (M(36,340,248),b,dot(B,B)+5*Q*w),
        (L(96,520),J,dj),(L(-72,256),S,ds),
        (F3,T@U,b@R+c@p+dot(T2,T2)-g*tau),
        (F2,U,b@p+tau-g*w),(F1,R,w),(F0,p,-5*g)]:
        val+=u*u*coeff.v*(div+Z@direction)+u*(coeff.d@direction)
    return val

# Explicit small matrices and the B3 column. Arguments are in increasing
# powers of s = t/u. Use six rows including zeros at the end.
def pol(*w): return vec(*w,*([0]*(6-len(w))))
L00=pol(F(11,4),F(17,2),F(19,4),F(47,4))
L01=pol(0,4,F(1,2),-3)
L11=pol(0,F(5,2),10,2)
h0=pol(0,F(23,192),-F(149,96),-F(99,32))
h1=pol(0,F(61,24),F(455,48),F(27,16))
q=pol(0,F(31,12),F(215,24),F(11,8))
N00=pol(F(1,512),F(21,2),52,43,F(1,16))
N01=pol(F(7,3072),-F(1067,128),-F(171,8),-F(477,128))
N11=pol(F(1,256),F(51,8),F(71,18),F(55,192))
a6=pol(357,170,-33,558)*F(1,100)
a8=pol(0,27,-72,48)*F(1,512)
a9=pol(0,600,-720,216,1)*F(1,32)

def parts(row):
    T,Z,x,r,B=row
    A,d,D=T[0,0],T[0,1:],tf(T[1:,1:])
    z,k=Z[0],Z[1:]
    S=dot(D,D)
    def gram(*vs):
        G=vec(*vs).reshape(len(vs),-1)
        return G@G.T
    U=gram(A*A,A*z,x*(A+r),A*r,z*r,x*r,r*(A+r),d@d,d@k,S,B[0,0,0])
    V=gram(d*A,k*A,d*z,d*x,d*r,k*r,D@d,D@k,B[0,0,1:])
    W=gram(D*A,D*z,D*x,D*r,tf(outer(d,d)),tf(outer(d,k)),tf(D@D),tf(B[0,1:,1:]))
    L=gram(d,k)*S-F(4,3)*gram(D@d,D@k)
    B3=B[1:,1:,1:]+F(1,6)*sym(B[0,0,1:],eye(4))
    b3=(B3*D).sum((1,2))
    fixed=(L00*L[0,0]+2*L01*L[0,1]+L11*L[1,1]
           +q*dot(B3,B3)+2*h0*(b3@d)+2*h1*(b3@k)
           +(N00*(A+r)**2+2*N01*r*(A+r)+N11*r*r)*r*x
           +a6*(F(7,12)*S*S-dot(D@D,D@D))*F(1,3)
           +a8*F(2,3)*r*x*S+a9*r*x*(d@d))
    return (U,V,W),fixed

ends=[
([0,1,0,0,1,0,1,0,1,0,1],[3,3,3,3,3,2,5,3,3,3,3]),
([0,1,1,0,0,1,0,1,1,1],[3,3,3,3,5,3,3,3,3,3]),
([0,1,0,0,0,1,0,1],[3,3,2,3,3,3,3,3])]
def orders():
 for j,(l,h) in enumerate(ends):
    for e in (0,1):
        yield j,[(i,k) for i in range(len(l)) for k in range(l[i],h[i]+1) if k%2==e]

def main():
    f,row=inputs()
    t=f*f; u=1-t
    L=target(row,f)/96
    lists,fixed=parts(row)
    rhs=sum(w*t**i*u**(5-i) for i,w in enumerate(fixed))
    data=integers('main.txt')
    border=np.zeros((10,6),dtype=object)
    sizes=[]
    for j,seq in orders():
        n,d=next(data),next(data)
        assert n==len(seq) and d>0
        M=lower(data,n)
        assert pd(M)
        sizes.append(n)
        for a,(i,k) in enumerate(seq):
            for b,(h,l) in enumerate(seq):
                w=F(M[a,b],d)
                assert (k+l)%2==0
                r=(k+l)//2
                if j==1 and max(i,h)==9:
                    if i==9:border[h,r]+=w
                else:
                    rhs+=w*t**r*u**(5-r)*lists[j][i,h]
    assert next(data,None) is None
    expected=np.zeros((10,6),dtype=object)
    expected[6],expected[7],expected[9]=h0,h1,q
    assert (border==expected*F(8,9)).all()
    print('Main',sizes,'terms',len(L),len(rhs))
    assert L==rhs
    print('Main identity and signs passed')

degree=8
alpha=F(4,3)

den=8192
field={
    'b': [(12054, 0, 0), (15496, 0, 1), (40638, 1, 3),
          (22836, 2, 3), (4776, 4, 1), (-3582, 5, 0)],
    'P0': [(21462, 0, 0)],
    'T2R': [(12904, 1, 0), (22078, 1, 4), (-30542, 2, 3), (129906, 3, 2)],
    'aTR': [(98728, 3, 0)],
    'rTR': [(47720, 1, 0), (55890, 1, 3), (147668, 2, 3), (-92038, 3, 2)],
    'gTR': [(140362, 0, 1), (309454, 1, 1), (72828, 3, 1), (-14591, 4, 0)],
    'wR': [(336, 0, 0), (10434, 1, 0), (35680, 1, 1), (21504, 2, 1)],
    'sR': [(-25648, 0, 0), (54480, 4, 0)],
    'aaR': [(151146, 2, 1)],
    'arR': [(173398, 0, 0)],
    'agR': [(-99622, 0, 1), (151072, 2, 0)],
    'rrR': [(28, 0, 0), (117182, 1, 1), (22032, 2, 3), (329330, 4, 1)],
    'rgR': [(213452, 0, 1), (64184, 0, 3), (-376656, 2, 2), (172890, 3, 1)],
    'jp': [(46796, 0, 1), (16316, 1, 3), (-108568, 3, 0)],
    'awp': [(8862, 0, 0), (86778, 1, 3), (-35278, 2, 2)],
    'asp': [(83768, 2, 1), (-47398, 3, 0)],
    'rwp': [(28384, 0, 0), (69238, 0, 1), (45492, 1, 3), (64028, 2, 3), (39726, 4, 1)],
    'rsp': [(-161718, 0, 0), (-149486, 1, 3), (299546, 3, 1)],
    'gwp': [(-7864, 0, 0), (-1684, 1, 0), (15370, 1, 3), (-54684, 2, 1)],
    'gsp': [(-75348, 0, 0), (-357300, 0, 2)],
    'aaap': [(-70382, 0, 1)],
    'aarp': [(-77912, 2, 0)],
    'aagp': [(-55764, 0, 0)],
    'arrp': [(-39768, 0, 1)],
    'argp': [(-88886, 1, 0)],
    'rrrp': [(-5154, 0, 0), (-7956, 0, 1), (40668, 3, 1), (50106, 4, 1)],
    'rrgp': [(-6698, 0, 0), (-89652, 2, 2), (-54778, 4, 0)],
    'DR': [(66870, 0, 0), (176068, 2, 2), (154590, 4, 0)],
}
def wall():
    def q(name):return sum(v for v,j,k in field.get(name,[])if k==0)
    assert 2*q('b')+q('wR')+q('awp')-q('rwp')==den
    assert (q('T2R')+q('aTR')-q('rTR')+q('sR')-q('arR')+q('rrR')
            +q('aaR')+q('asp')+q('aaap')-q('aarp')
            +q('jp')-q('rsp')+q('arrp')-q('rrrp')==den)
    assert len(field['P0'])==1 and field['P0'][0][1:]==(0,0)

def grams(row):
    T,Z,x,r,B=row
    a,b,C=T[0,0],T[0,1:],tf(T[1:,1:])
    h,k=Z[0],Z[1:]
    I=eye(4)
    s=dot(C,C)
    def gram(L):
        A=np.array(L,dtype=object).reshape(len(L),-1)
        return A@A.T
    # Scalar, vector, tensor, corrected pair, cubic and pressure.
    S=gram([a*a,a*h,x*(a+r),a*r,h*r,x*r,r*(a+r),b@b,b@k,s,B[0,0,0]])
    V=gram([b*a,k*a,b*h,b*x,b*r,k*r,C@b,C@k,B[0,0,1:]])
    W=gram([C*a,C*h,C*x,C*r,tf(outer(b,b)),tf(outer(b,k)+outer(k,b))*F(1,2),
            tf(C@C),tf(B[0,1:,1:])])
    U=gram([(sym(v,C)-F(1,3)*sym(C@v,I))*F(1,3) for v in (b,k)]
           +[B[1:,1:,1:]+F(1,6)*sym(B[0,0,1:],I)])
    M=gram([a+r,r])*r*x
    M[0,0]+=r*x*(b@b)
    L=gram([b,k])*s-F(4,3)*gram([C@v for v in (b,k)])
    L[0,0]+=F(1,3)*(F(7,12)*s*s-dot(C@C,C@C))
    L[1,1]+=F(5,3)*((b@b)*(k@k)-(b@k)**2)
    M[1,1]+=F(2,3)*r*x*s
    return [S,V,W,L,U,M]

def contractions(row,f):
    T,Z,x,r,B=row
    p=col(f,0,0,0,0)
    Z=Z*f; B=B*f
    t=f*f; u=1-t; g=u*x; y=2*r+g; Q=x*y
    G=T-eye(5)*g; R=T@p; W=R+p*r; E=-W*y  # E stands for u grad r
    U=T@R; T2=T@T; Bp=B@p
    w=dot(T,T); tau=dot(T,T2); K=w+r*r; a=p@R; s=R@R; h=p@Z; e=p@E
    b=(B*T).sum((1,2)); c=(B*T2).sum((1,2))
    dt=2*G@p
    dR=Bp+G@T
    dU=B@R+dR@T
    drift=(alpha-2)*Z
    y0=-u*u*K*(4*Q+alpha**2*F(1,4)*(Z@Z))
    defect=(b-Z*K)*u+E*r
    def pair(name):
        v,d=0,0
        for m,j,k in field.get(name,[]):
            v+=m*t**j*u**k
            if j:d+=m*j*t**(j-1)*u**k
            if k:d-=m*k*t**j*u**(k-1)
        return v*F(1,den),d*F(1,den)
    # Derivative and pressure contributions
    gam,dgam=pair('b')
    b0=b+p*tau
    div0=dot(B,B)+5*Q*w+3*c@p-5*g*tau
    y0+=u*u*(gam*(div0+drift@b0)+dgam*(dt@b0))
    # Symmetric pressure term. p and W give a first-order expression.
    press=F(1,2)*(p*(W@E)+W*e)
    divp=t*(E@E)+2*e*e+F(9,2)*Q*u*u*(W@W)+2*u*(W@T@E)
    divp+=F(1,2)*u*e*(w-5*r*g)+F(3,2)*u*(E@(Bp@p))
    y0+=pair('P0')[0]*(divp+u*(drift@press))
    # A scalar and u times its gradient
    A=(a,(Bp@p+2*G@R)*u)
    M=(r,E); N=(g,p*u*Q); D=(w,2*b*u)
    S=(s,2*dR@R*u)
    J=(R@U,(dU@R+dR@U)*u)
    V=(W@W,2*((dR+G*r)*u+outer(E,p))@W)
    def mul(*args):
        v,d=1,0*p
        for z,dz in args:v,d=v*z,d*z+dz*v
        return v,d
    sets=[
        (T@U,b@R+c@p+dot(T2,T2)-g*tau,dict(T2R=(1,0*p))),
        (U,b@p+tau-g*w,dict(aTR=A,rTR=M,gTR=N)),
        (R,w,dict(wR=D,agR=mul(A,N),rrR=mul(M,M),rgR=mul(M,N),
                  DR=V,aaR=mul(A,A),sR=S,arR=mul(A,M))),
        (p,-5*g,dict(aaap=mul(A,A,A),aagp=mul(A,A,N),aarp=mul(A,A,M),asp=mul(A,S),
                     jp=J,awp=mul(A,D),arrp=mul(A,M,M),argp=mul(A,M,N),rwp=mul(M,D),
                     rsp=mul(M,S),gwp=mul(N,D),
                     gsp=mul(N,S),rrrp=mul(M,M,M),rrgp=mul(M,M,N)))]
    assert set(field)-{'b','P0'}<=set().union(*(q.keys()for _,_,q in sets))
    for X,div,terms in sets:
        for name,(v,d) in terms.items():
            q,dq=pair(name)
            y0+=u*q*(u*v*(div+drift@X)+d@X)+u*u*dq*v*(dt@X)
    out=[y0]
    for X,m in [(R,4),(p*a,3),(p*r,4),(p*g,3),(Z,4),(p*h,3)]:
        out.extend(u**(i+1)*t**(m-i)*(defect@X)for i in range(m+1))
    return out

def good(P):
    full = False
    for A in P:
        I = [i for i,b in enumerate(A) if any(b)]
        if not pd([[A[i][j] for j in I] for i in I]): return False
        full |= len(I) == len(A)
    return full

def half(P):
    I = range(len(P[0]))
    return [[[2**(10-j)*sum(comb(10-k,j-k)*P[k][a][b] for k in range(j+1))
              for b in I] for a in I] for j in range(11)]

def visit(P, depth=0):
    if good(P): return 1, depth
    assert depth < 19
    L = half(P)
    assert pd(L[-1])
    a,b = visit(L, depth+1)
    c,d = visit(half(P[::-1]), depth+1)
    return a+c, max(b,d)

def signs(C):
    n=len(C[0])
    r=[int(C[-1,i,i]!=0)for i in range(n)]
    P=np.zeros((degree+3,n,n),dtype=object)
    for i in range(n):
        for j in range(n):
            e=2-r[i]-r[j]
            # P_ij represents u^(r_i+r_j) times the old entry.
            for v in range(e+1):
                P[v:v+degree+1,i,j]+=C[:,i,j]*comb(e,v)
    return visit(P.tolist())

def equal():
    wall()
    f,row=inputs()
    t=f*f; u=1-t
    data=integers('equal.txt')
    scale=next(data)
    assert scale==4423680000
    v=[scale]+[next(data) for _ in range(27)]
    y=contractions(row,f)
    assert len(v)==len(y)
    lhs=sum(a*b for a,b in zip(v,y))
    rhs=0
    checks=[]
    for G in grams(row):
        n=len(G)
        C=np.stack([lower(data,n) for i in range(9)])
        checks.append(signs(C))
        for i,H in enumerate(C):
            rhs+=dot(G,H)*t**i*u**(8-i)
    assert next(data,None) is None
    print('Equal',checks,'terms',len(lhs),len(rhs))
    assert lhs==rhs
    print('Equal identity and signs passed')

if __name__=='__main__':
    main()
    equal()
\end{verbatim}
\endgroup

\subsection{Weighted input}\label{s.weighteddata}
The following is \texttt{main.txt}. For each form in the order~$U,\widetilde V,W$ read the even and then the odd matrix. Every matrix starts with its order and denominator, followed by the lower triangle in row order, including the diagonal. Line breaks are immaterial.
\begingroup
\fontsize{9}{10.7}\selectfont
\begin{verbatim}
18 18432000
6285000 -24475572 779204448 -8524380 93161064 32550024 6300000 -17692452 12941940
92880000 6719220 -38229936 -6017784 -6079962 46167768 -270000 -426612 -455460 -4439100
1283172 240000 -7089372 549077088 67492344 49243716 -32095612 -3458544 437712456
-4334904 77439492 19446948 61562892 -16480452 -3210168 88891896 63464520 -4998900
12425088 -15947904 -92880000 4467156 4361100 -50994492 -63132036 93456000 1574760
-40189360 -5665488 -22200 -1792716 -33564 -27502272 -5385696 728238 2640000 -5756388
-247891944 -3551460 -32683740 19170044 2629548 -215435544 -50564352 29998836 11366592
150751296 45772572 -1016733894 -168001248 -74291412 44798988 4335576 -749317524
-190235604 88721412 59030412 306835038 1540055640 1001100 -63434064 -12406848
-15772872 -9829560 510852 -52913706 -18388572 17459340 5161488 21907830 115098456
14047977 -7692996 1062558036 106481028 24925416 11988624 -2023212 799222824 118578240
-30528072 -59008032 -401040936 -1392181818 -112270209 1628562489 -16142244 25538724
645420 -47457564 -22885380 1868676 -27447852 -8566968 45784836 -1024968 19762488
-22892748 9853992 -49536057 65332752 2266470 -7140504 -8169144 -11534880 -1888164
393264 -8197332 -11114640 12780384 1370916 -2870424 38254674 5192310 -10350339 1479786
4160640 -10132896 271338432 38784600 33854484 -9391860 -1876368 209306010 64627788
-37426680 -16530012 -100915176 -424415760 -34858596 393092988 1981944 -11190674
125043672 -2539956 82523772 21186624 1989648 -1996152 -29304 61386888 3140760 -3120888
-3964788 -10278168 -113301504 -7492188 108002244 -8563692 -2503764 23159628 19778064

22 6144000
125376048 27005592 206782000 17059460 18881712 19200000 -1185400 39088000 20686996
33792000 -4394256 25698232 19310020 38549356 349285308 8195080 -66056000 -8231428
-15616000 47145372 38400000 98462464 37580732 31020312 26136636 105610416 13318940
120371968 36914372 202417194 20505196 40123704 35210604 -63955296 48926724 207658388
13302496 -6726044 0 -369880 9286856 5559100 13036076 -836740 6144000 -1380080 31049716
12319564 18432000 -2957984 -21760000 7676428 41661420 3246580 30720000 -43661384
-81437396 -28787852 -45227136 -283289652 -16538428 -129133416 -112559092 -20763808
-37296400 317802508 -51226340 -17115580 -1790020 1757200 21112636 10120 -33004516
-21629540 -8608000 80044 6358332 29568000 -163838096 -43612704 -15539700 9703504
11656512 -265892 -122403804 -83957664 -30553260 -36075940 126507156 70874784 319547868
14286808 -132112000 -17732508 -31232000 92088192 76608000 23842172 -127616000 10911808
-43520000 -31200100 411720 1372060 153600000 166315264 85092488 11567972 -8705432
-28810020 -5430684 116009912 101069524 18012288 4474564 -63393168 -75174852 -244576956
-11825524 251233372 -16710276 -40127900 -19626140 -35099536 -177951900 -15189432
-75932908 -51945386 -8892888 -12492640 173992992 -397720 31308864 -30575448 -16110964
110236699 -12185956 16172112 -5483764 -1061140 -25834504 -9294956 -18954556 12167336
-2291316 -1181776 25284764 -586724 19990008 -17814436 -7015292 13374152 7680000
-2992616 -5667108 -9197736 -14906012 -27388040 -1583844 -17383508 -3336396 202356
403872 16311916 384884 -16088840 -3245188 5572224 19686704 1399208 10752000 52730924
20670304 -2920532 -9400976 -26025020 -622456 28443636 29419012 9477464 2906480
-14800940 -29231284 -92842460 -1145656 86388828 2349052 63196 6235468 35467916
-12845424 6220488 -7726708 -11143032 -44646676 -11424000 -28238812 4594572 -3619768
2469840 35680000 4115296 4096948 -22848000 -6377320 29450434 4914976 10172371 728028
13758720 19766652 31122224 19520000 22715736 65496784 -2427632 45089768 32479952 0
8396792 -65119704 0 -15554104 -6161244 16529396 -42393180 -7808000 -11627320 -3965412
-12372184 27776000 6715852 33908000 12046056 19680000 18733016 -11136000 19401752
33472000 -227712 9216000 -25454404 -3291840 -615588 -22272000 8080432 -20208000 785884
-9024000 -1195692 -6608000 13823656 12864000

15 13824000
13582350 -63255051 501406938 18019674 -72673605 114558912 -20513385 168228054 -4871448
193556034 23169654 -133427007 93927024 -48760659 111456000 39892635 -206150022
56743011 -110506572 68343255 180998100 -869139 5393241 -3982797 2557548 -5008851
-3032226 288000 13464090 -10452789 116612685 72311661 78921171 54492957 -3763674
217670220 42000840 -251858475 18019377 -114442992 46519020 180411039 -1938150 6533226
207928224 11449467 -45017685 42399126 -5154705 43010730 -14569065 -1365669 -3332178
-22491261 71377596 2643993 -28963908 17875881 -3808602 16106760 9866979 -633681
16099434 6723855 5953797 5134140 -34907085 452204046 -93513258 147339423 -152620974
-115440111 6635430 -5321556 -144838908 -59308020 -41492151 569493900 -20888712
40126581 -9710541 -12890286 7474995 -56507697 -741186 -25348113 -63131508 -4444740
6284673 -92000916 171729882 -2227194 108461637 39219624 112888701 196074 -25469001
197712 109391121 -51090786 120393 -358410 127737690 -31872036 102297060 -979758
2044908 -8260245 9188640 5270877 -9571707 -192924 -1570842 -4825917 -6192 2138585
-41215600 107471441 549036 108450928

21 13824000
217670004 -241496973 1382741550 44126910 39008853 43200000 44886843 109077993 1472544
76032000 62470584 42482556 12338469 32943033 69120000 -23191344 187225956 -5473179
33538527 13813983 96768000 109073025 673872462 82521783 195616458 67624659 128002446
882977490 29424906 -177467778 -3564693 -20916351 -7415874 -10656000 -86323050 28800000
96627600 271592802 62192529 66184344 93322233 55496763 292127274 -32060322 220792437
-171415476 723662892 12838734 36706878 -39544875 153870858 424479483 -76119255
79296921 682328295 61055550 -354493242 -5339952 -41658327 -13695426 -21312000
-169547562 57384000 -60486525 -157425354 115200000 3849174 -9487701 0 6852951 5155461
1860714 2968731 1989288 6213798 -42653511 4865139 13824000 -20883474 139736520
-7780077 41472000 11922912 -908712 73323468 -34740351 18800316 44622054 -69306327
-4584798 69120000 182127780 -168514218 83294802 6818841 55829493 -38079468 73268613
21942729 128657772 -151759908 47834118 3293055 -30412188 238663008 -43068645 382384404
-26937792 52796610 44309718 34756434 128972943 -58320000 66540024 51374547 -116640000
6888294 61559127 -88427502 275428188 -45649197 79158654 0 -13703301 -22360878 3464037
5026059 -8404380 -14483106 53287641 -16328115 0 -862560 -30948795 -531126 46080000
12040713 -28484415 23413842 0 -4085199 -26837082 21793248 0 11234799 -32304141 0
5307300 0 47288214 -47055339 6295059 36864000 72409194 222117219 43920000 52641540
70272000 46249992 237979926 -26350875 162090288 94805064 -50735349 0 17675973 86206410
52997598 -11712000 2127429 124992000 -16532856 228114000 2242836 44280000 19421307
65664000 166875876 -25056000 66739815 131994135 -50112000 2939634 20736000 -26487288
65016000 4496607 -12960000 53827470 59616000 979758 3030462 0 -4922721 0 -4533525
-5270877 -189396 192924 -6807087 167499 0 -2893374 -666585 210456 31232000 2645163 0
-2732139 31744000 -5075370 0 13182966 0 -4655115 0 9761103 0 8377929 4658418 0 2899566
0 21933144 -38016000 6363396 20736000 2183103 0 814536 16896000

13 3072000
4800510 473052 21512680 1886034 -7695868 24782896 1082480 -7068360 -11292760 12384000
38528 -1403040 476050 515359 96000 -29544 428170 527044 -623584 -31026 32000 3941424
-18707310 5949296 9022636 1343018 -505030 21388078 -3691554 72540 -2723412 -219280
-64798 -3182 -3432662 2936894 -3800426 -33526296 17782378 5360424 2231452 -431016
27208264 1562712 60112238 2833882 -28851412 805562 17845636 1957682 -964496 29549206
-2182386 38937910 46937464 1552000 -199124 -221558 1120000 36792 -48000 1685890
-1146460 -1048714 1895016 551680 -2318904 -18575088 14782806 -490566 1212366 -69888
14139274 790482 34865404 18817804 -875452 21409620 1534846 -27247074 22451204 1487508
1817898 -179822 24828762 -2474148 46382504 31914716 394578 28308492 42534632

15 1536000
21598386 -3535926 6929756 3569878 -2274104 3840000 7613909 -1758242 1484276 3072000
2145311 7851458 566380 1609975 35468641 182792 -3765432 2813332 1248305 8576472
9583076 4927369 8837514 401720 1822540 27413930 2360480 24476314 -24899700 8549727
-2626393 -9663923 5560785 -1321565 3175995 35897766 4125734 -7767156 -522563 4506174
10654545 14124938 62027 -15589432 39115767 -7189027 -1900490 2484542 -2090693 1944176
5730408 -1771932 9236069 2244240 7680000 7856225 1634645 3189184 2981898 16108140
4848172 13466293 -3911314 3272432 553634 10752000 -6612986 -2129294 1990779 -2314327
-3341113 2951999 -4908487 8184299 -1897995 6136950 -1683794 5761852 1560838 -1208000
-493076 1632000 7305817 4902850 3280000 -4531979 13578434 341984 2556371 -1484885
5192960 -2983423 -819720 3904000 -128659 12488246 9105911 6595498 6405074 7101776
7808000 6697059 4602711 3005802 11904000 6871257 -208000 1415057 3168000 10923051
4438121 8160000 -7405028 9296000 -766417 6720000 -2608048 4144000 3798342 5952000
\end{verbatim}
\endgroup

\subsection{Equal-weight input}\label{s.equaldata}
The following is \texttt{equal.txt}. The scale and the multiplier coefficients come first. In each of the six blocks the nine lower triangles are ordered by increasing exponent of~$t$. The orders and the formula for the multiplier are given in the proof of~\lref{equalidentity}.
\begingroup
\fontsize{9}{10.3}\selectfont
\begin{verbatim}
4423680000
-27487862784 -234129014784 -302435500032 -22056468480 -17430626304 18956353536
116469301248 25084477440 -160787939328 -8655814656 -103154024448 -400656678912
-132134879232 -24015273984 2669248512 -43548917760 -87409262592 -6229426176
-5978161152 -60081094656 -158994579456 -13982810112 -18287935488 595427328 42892001280
22620045312 -52965163008

283500000 0 0 661162500 0 2659500000 0 0 -142482240 18900000 0 0 0 0 0 -774653868 0
-2659500000 110149632 0 3049380000 0 0 0 0 0 0 0 151020288 0 495910512 -19021824 0
-716255568 0 234399744 0 0 0 0 0 0 0 0 0 -66268800 0 -364369104 26542080 0 245101104 0
4045824 0 88444416 0 0 0 0 0 0 0 0 0 0 0

320133853125 6169478940 20402319360 -457613212500 -19602368640 1520649990000
218597463666 -10808429040 -198438339456 212111654832 6070173696 0 -40000275648
-3440015424 16321855488 358395349680 18772132032 -1228036686912 140368232448
53464596480 1010260890000 -66581692416 -2217148416 87199816896 -46735807680
32655372480 -21492449280 90506947968 299801199888 -9426957552 -655777882224
161217790344 4079523456 510371879184 -89230984128 424749768192 18291464064 -1935802368
-10026749808 23863052160 -123420672 4076069616 -3549071232 24798514176 6297403392
62082763308 3797894736 -84983226192 18360033912 -10146813120 51678890496 -41966735904
78320924064 1813353984 28573969872 27224289810 -17628709680 21199733640 50885303760 0
-21199733640 0 14215221576 7051483872 -5578875000 26034750000

1192102785000 62796271320 94256885760 -1426527483750 30696990480 2479670010000
827352745992 -32417441568 -586430879616 916983951984 270729216 0 -45065752128
5265942336 75405508608 687507945210 -62104164048 -1044504725616 202546593792
143188770816 443988810000 -567953620992 -11840421888 719005356000 -350600966784
199692160704 -138736336896 728485574400 1601414882640 93486361968 -1359530715744
1218085485264 -254799665856 235650809088 -1175103263808 1471784148864 -160005603852
-67358490624 429670107648 -111843290160 -137503014912 -503943520032 -265366612800
-69751521792 25977692160 393310218672 68221686816 -711440331624 244176033600
-28055728512 386732885112 -247544148384 513943955424 40919329728 129436286208
71682774930 -89923142880 -27309750480 257157129240 0 18617640480 -28121580000
139177608696 22727966400 -32954175000 153932940000

2076283428750 112630351500 229577134080 -1108643287500 85062942720 1405432080000
1717695309384 106622114400 -698127291072 1804354638768 -237831634944 0 34161281280
-281567048256 183661707264 192799491732 -18124210368 -640020649824 -112567173120
171802902528 403255800000 -1659527184384 172064784384 1749178238400 -1241215126848
611455474944 -210393759744 2720584782720 2001295080864 -898256083680 -2906458095240
1207604222640 -19070989632 1842710588424 -2484791819712 4941356832000 361877623308
127960694784 -167291885808 613724149296 139702026240 431605445616 -10777212288
281559390912 149855772672 541907026200 -84013886448 -367435505232 161340296256
-86951270016 121032178416 -685726479648 804943889280 -128691507456 227109669216
134929003500 -189399317040 -45410877720 279947801160 0 -13356782280 -119133180000
424585132128 68173447392 -24511950000 261755550000

1932357076875 37319455080 167378534400 -801555463125 26672993280 1088773515000
1946773796130 40473427968 -596594426112 2086009439760 -174825603072 0 22102321536
-275497888320 133902827520 22532517333 36821818944 -154079660376 11315331072
103120846848 122001795000 -2446697594880 144910024704 1276070302080 -2052366494976
693739966464 42205446144 4619300203008 1407423207744 742754127312 -268857797076
1198853147016 423746603712 -4280719212 -1805697211392 1807192916352 -62651000628
-54824878080 86587953696 -67931509680 38949617664 -56910471840 580034313792
238737843648 129576296448 235726472916 80034682464 -278463588156 156050782200
-4329167616 -30988769220 -791335803744 82254813120 -93159312768 179748851760
243205718670 -137045167200 -102318083280 230109125400 0 2166983280 -206054280000
307628143704 71196078528 -46124505000 172485180000

1534352220000 -40571308260 15926784000 -599394886875 14966239680 242153820000
1430237301624 -48658687200 -547121560608 1366877803248 -66920988672 0 42380530560
-53983193472 12741427200 -86584386537 843903360 -4578134256 -91771453440 -5910921216
35640000 -1983696666624 27320205312 1128420102240 -1897147023552 299034934272
148343242752 3966215804928 3121647102936 -39499307856 -1014317730612 3043179216288
-163406660544 152813103444 -551368548288 3043668410496 -6934894848 1712406528
8362208808 50639861376 -17795579904 812645208 23645696256 250676589312 41940467712
274092826320 2609039952 -87581170404 224053857216 -16665533568 9003258900
-381953262240 203627653056 -33871046400 53178376320 253299977010 -32229342000
-48707712180 276705430560 0 -10059947820 -184579560000 129510994392 23763593952
-10222875000 76112190000

806026140000 -37587096720 4270817280 -139380952500 3863160000 34768440000 797291851680
-36805650048 -135430199424 790108443360 -23478239232 0 6554526912 -23771646144
3416653824 0 0 0 0 0 0 -1178804551680 21545533440 430475008032 -1052990281728
71841788352 -7077003264 2158901147520 -291000906504 34112279808 -24780263040
-305540685792 -6819325056 0 -1681010972928 651386821248 2896944480 -2045067264
443896416 1690851456 1730101248 0 17377034688 -7410382848 2289328128 19388499984
881271360 -10561050000 17298105984 -1673911296 0 -192795681600 43902469440 -269066304
5559073920 67994811720 -5270408640 -8692110000 66860475840 0 0 -86921100000
-46152254304 2257020288 -193860000 8006040000

0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 -278761905000 7726320000 69532456320
-270859785408 13109053824 0 868453149312 0 0 0 0 0 0 -49532712192 0 0 0 0 0 0 0
887350464 0 0 0 0 0 0 0 0 -21122100000 0 0 0 0 0 0 0 0 0 -17384220000 0 0 0 0

0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 139073760000 0 0 0 0 0 0 0 0 0 0
0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0

605159424 0 0 0 0 0 1090879488 0 0 4255200000 19021824 0 0 -138903552 30240000 0 0 0 0
0 0 319389696 0 0 1060229952 31408128 0 484638720 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0

258549940224 -7472922624 20402319360 15578873856 1935802368 32643710976 -132835147776
-8922120192 -16204693824 1509996060000 208914038784 -32574652416 -15208169472
-66799779840 241288740864 12260671488 0 123420672 -34879832064 30547279872 16321855488
147762907776 -18410913792 8353955520 -347959198656 182213508960 28635807744
180547369728 23358799872 0 386629632 -19437846336 17425760256 0 12105203712 2364735488
49862372256 -17628709680 -28205935488 33919573824 81416486016 0 42950064384 4700989248
52069500000

-61360865280 161395310592 28050432000 -12758777856 67358490624 150811017216
-1175821664256 -508429467648 48346908768 2693207880000 624715628544 -105152643072
258101379072 524793102336 1774114209792 416953516032 0 137503014912 -34476834816
306377441280 22440345600 727279209216 24286840992 -78727050432 -836975652480
799579615680 88455455424 700363766016 -133947703296 0 -78653472768 -6488869248
-179783663616 0 -37430275776 21725446144 72872406648 -56819916000 -143877028608
117836381232 379527686784 0 315915322464 15151977600 307865880000

2358807478272 -230901055488 191645736960 1054078894080 -127960694784 367323414528
371889930240 70482935808 94978700352 1616872320000 1374969987072 -307374096384
352360267776 2089292562432 3161310806016 -550645530624 0 -139702026240 -217564545024
282146291712 153316589568 -727462924992 -35690036256 -636074140032 -703597115232
-217799948736 137506008384 922435407360 -27350728704 0 79635087360 163236604608
332168822784 0 373430536128 118961733632 -205156485720 -170433618480 -303038907264
217664739648 368450621856 0 634231534752 45448964928 523511100000

2356398784512 242867109888 249268592640 -691614941184 54824878080 267805655040
-1029995495424 -154816413696 31910269248 1091162880000 205527269376 -875903238144
56495259648 -223138824192 2246158909440 -18889555968 0 -38949617664 21908275200
-48307912704 199414874112 1058277310272 -622404431136 228031664832 -572225926896
1119061717344 1007914176 3777937228800 238692925440 0 -16780787712 91266982272
121898926080 0 248423589312 85037416448 173051177112 -177990196320 -219272267520
28846210752 101588696640 0 574072199136 47464052352 344970360000

-2999997775872 70047203328 70286069760 24763760640 -1712406528 25482854400
200772698112 -25859063808 24683371488 49991040000 -2651332608000 -41067233280
251690139648 933378785280 62731321344 -241494884352 0 17795579904 31581093888
302385512448 56228855808 299892670272 121903868160 -259509163968 -197557251696
432324991872 101263666176 -137285293824 -93487398912 0 -8221409280 16596361440
76085968896 0 78379478016 29742137344 266790908736 -59408984880 -51566947200
-8952091488 232530880896 0 187090892928 15842395968 152224380000

2731226923008 -48408330240 5015101440 -60237250560 2045067264 6833307648 -161913126960
1487683584 1931580000 11589480000 1565945118720 -83907035136 45092339712 -3865411584
2272132546560 -33224491008 0 -1730101248 4476764160 47852273664 4012081152
194931797184 -1039056768 14821090560 -24473880000 -21522533760 -21733680384
128123270400 -2316681216 0 -2197241856 0 38785499136 0 -3669828864 1372061696
178023556512 -5642550720 -8432653824 -8692110000 39924745344 0 -2923249536 1504680192
16012080000

0 0 0 0 0 0 0 0 0 0 -323854067808 2975809536 3863160000 23174536320 -100311810048 0 0
0 0 8953970688 0 0 0 0 0 -48947760000 0 0 0 0 0 0 0 0 0 0 0 0 0 0 -17384220000 0 0 0 0

0 0 0 0 0 0 0 0 0 0 0 0 0 0 46357920000 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0
0 0 0 0 0 0 0

586137600 0 0 -164560896 0 2127600000 -26542080 0 -55296000 15120000 -319389696 0
1055490048 -31408128 655147008 0 0 0 0 0 0 0 0 705240000 0 296386560 0 278986752 0 0 0
0 0 0 0 0

9162768384 8576188416 16321855488 406536192 4530233088 -14205240000 14219476992
4582490112 28671197184 66391031808 11487412224 -23230955520 -12688441344 13007831040
17466015744 -4947886080 -386629632 -5827313664 -46061568000 -9985130496 35128410112
4131540000 -4959000000 -7782480000 27974700000 15217901568 -27490959360 25306680384
-6114943152 -14102967744 16959786912 40708243008 32401113696 -28205935488 22315500000
44631000000

147338182656 43708170240 75405508608 -63914213376 50017944384 461789640000
-163449225216 22545285120 292744986624 264392736768 -549912969216 -23954669568
209454612480 -21127495680 512200654848 106512482304 78653472768 -125008330752
72678408192 104421408768 25203998720 -54255960000 -29320560000 151115220000
134472960000 -58261192704 45819150336 23387141376 -169912807056 -71938514304
193528175616 200656183392 129061485216 -90911865600 141387660000 263885040000

308308377600 298249371648 183661707264 -166961184768 84724690176 286636320000
23807803392 207765209088 579817488384 670650679296 1205461204992 454499500032
-248246304768 850674548736 -625176576000 61144104960 -79635087360 -350435524608
-540673671168 -70734643200 209036541952 -267401520000 -49858200000 272560680000
158954400000 508283928576 -342661349376 165749012352 -385398475200 -151519453632
310617409824 276848000928 -175644208512 -272693789568 230051880000 448723800000

513744519168 100008345600 133902827520 5116870656 36854394624 56164860000 160671596544
155291959296 246719692800 759088447488 -448441270272 -389183864832 211727056896
-573168697344 1884630564864 365051805696 16780787712 -185342902272 -157877600256
142041268224 359004602368 -219448980000 -32854320000 37661490000 103993740000
-1019277803520 -220895576064 218368854720 -293318918064 -109636133760 94585565376
103378468320 -73329294816 -284784314112 203823540000 295688880000

-51692912640 46871101440 12741427200 55286267904 384015744 23760000 -40114814976
27411333120 83648249856 218689044480 13556809728 217844563968 31395741696 154860208128
-2033829347328 -50832949248 8221409280 -13969981440 -211708035072 -85661908992
94022991872 -7880760000 -14497560000 1757430000 64422000000 333388431360 -25801555968
81855671040 -32397961392 -25783473600 12857414256 131110040448 -61106777568
-95054375808 79175340000 130478040000

63556780032 994443264 3416653824 0 0 0 87826415616 892698624 0 134048563200
-31435997184 -2176450560 0 63510773760 933209358336 -15576662016 2197241856 0
-25641418752 -21805645824 7646445568 2554200000 -1524960000 0 12884400000 68155637760
-6768672768 12964458240 10684685376 -4216326912 0 23883852672 66066057216 -9028081152
10346400000 13724640000

0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0

0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0 0

836960256 0 0

19249201152 -5785288704 9047703552

-20649295872 -3654844416 19367215104

127232557056 99969417216 121268944896

235614044160 157985538048 131596468224

141044613120 93261348864 39267729408

17988894720 2147696640 2520563712

0 0 0

0 0 0

86704128 0 0 0 0 0

51937984512 17262084096 21822455808 5042806848 -14102967744 14877000000

-260405673984 -44007211008 9219391488 -23610487392 -45455932800 87961680000

400658006016 222142611456 96142934016 -268522844256 -136346894784 149574600000

764086763520 328049934336 203455217664 -271846797408 -142392157056 98562960000

145564729344 140579241984 50883379200 -106321598784 -47527187904 43492680000

137357475840 24703598592 4474552320 -25062331392 -4514040576 4574880000

0 0 0 0 0 0

0 0 0 0 0 0

167697216 -135364608 110592000

71375192064 -23959093248 6901825536

-143772696576 71211515904 -20659470336

-119899422720 -61473226752 19319095296

428005195776 8417378304 -5852086272

-284527558656 7415857152 335314944

57584812032 -2079571968 71280000

8847360 0 0

0 0 0
\end{verbatim}
\endgroup
\clearpage

%% file: main.bbl
\begin{bibdiv}
\begin{biblist}

\bib{AC}{article}{
      author={Alt, Hans~Wilhelm},
      author={Caffarelli, Luis~A.},
       title={Existence and regularity for a minimum problem with free
  boundary},
        date={1981},
     journal={J. Reine Angew. Math.},
      volume={325},
       pages={105\ndash 144},
}

\bib{CJK}{incollection}{
      author={Caffarelli, Luis~A.},
      author={Jerison, David},
      author={Kenig, Carlos~E.},
       title={Global energy minimizers for free boundary problems and full
  regularity in three dimensions},
        date={2004},
   booktitle={Noncompact problems at the intersection of geometry, analysis,
  and topology},
      series={Contemp. Math.},
      volume={350},
   publisher={American Mathematical Society},
     address={Providence, RI},
       pages={83\ndash 97},
}

\bib{CV}{misc}{
      author={Carducci, Matteo},
      author={Velichkov, Bozhidar},
       title={A minimizing cone from {Cartan} polynomials in the
  {Alt-Caffarelli} problem},
        date={2026},
        note={\href{https://arxiv.org/abs/2609.35179}{arXiv:2609.35179}},
}

\bib{Colding}{article}{
      author={Colding, Tobias~Holck},
       title={New monotonicity formulas for {Ricci} curvature and applications.
  {I}},
        date={2012},
     journal={Acta Math.},
      volume={209},
      number={2},
       pages={229\ndash 263},
}

\bib{CM}{article}{
      author={Colding, Tobias~Holck},
      author={Minicozzi, William~P., II},
       title={Ricci curvature and monotonicity for harmonic functions},
        date={2014},
     journal={Calc. Var. Partial Differential Equations},
      volume={49},
      number={3-4},
       pages={1045\ndash 1059},
}

\bib{DFS}{article}{
      author={{De Silva}, Daniela},
      author={Ferrari, Fausto},
      author={Salsa, Sandro},
       title={Regularity of higher order in two-phase free boundary problems},
        date={2019},
     journal={Trans. Amer. Math. Soc.},
      volume={371},
      number={5},
       pages={3691\ndash 3720},
}

\bib{DJ}{article}{
      author={{De Silva}, Daniela},
      author={Jerison, David},
       title={A singular energy minimizing free boundary},
        date={2009},
     journal={J. Reine Angew. Math.},
      volume={635},
       pages={1\ndash 21},
}

\bib{FeldmanRegularity}{article}{
      author={Feldman, William~M.},
       title={Large scale regularity of almost minimizers of the one-phase
  problem in periodic media},
        date={2023},
     journal={Ars Inven. Anal.},
        note={Paper No.~2, 41 pp.},
}

\bib{Formal}{misc}{
      author={Feldman, William~M.},
       title={{one-phase-critical-dim}: flatness of one-homogeneous one-phase
  {Bernoulli} minimizers in dimensions at most six, in {Lean}},
        date={2026},
  note={\href{https://github.com/willmfeldman/one-phase-critical-dim/tree/03890af7b4a675a6a658586ba05392b5a51de0fd}{Source
  repository, version 0.2.0, revision 03890af7}},
}

\bib{FRAP}{misc}{
      author={Fern{\'a}ndez-Real, Xavier},
       title={Classification of blow-ups for the {Alt--Phillips} problem in
  three dimensions},
        date={2026},
        note={\href{https://arxiv.org/abs/2606.00538}{arXiv:2606.00538}},
}

\bib{FRSurvey}{article}{
      author={Fern{\'a}ndez-Real, Xavier},
       title={Overview and recent progress on the classical {Bernoulli} free
  boundary problem},
        date={2026},
     journal={SeMA J.},
        note={Published online October~25,
  \href{https://arxiv.org/abs/2611.26636}{arXiv:2611.26636}},
}

\bib{FRS}{misc}{
      author={Fern{\'a}ndez-Real, Xavier},
      author={Serra, Joaquim},
       title={The stability conjecture for the {Bernoulli} problem in dimension
  four},
        date={2026},
        note={\href{https://arxiv.org/abs/2609.05669}{arXiv:2609.05669}},
}

\bib{FTW}{misc}{
      author={Firester, Benjy},
      author={Tsiamis, Raphael},
      author={Wang, Yipeng},
       title={Stability inequalities for one-phase cones},
        date={2026},
        note={\href{https://arxiv.org/abs/2601.16966}{arXiv:2601.16966}},
}

\bib{JS}{article}{
      author={Jerison, David},
      author={Savin, Ovidiu},
       title={Some remarks on stability of cones for the one-phase free
  boundary problem},
        date={2015},
     journal={Geom. Funct. Anal.},
      volume={25},
      number={4},
       pages={1240\ndash 1257},
}

\bib{KSP}{article}{
      author={Karakhanyan, Aram},
      author={Sanz-Perela, Tom{\'a}s},
       title={Stable cones in the {Alt--Phillips} free boundary problem},
        date={2026},
     journal={Calc. Var. Partial Differential Equations},
      volume={65},
      number={3},
        note={Article~83,
  \href{https://arxiv.org/abs/2403.13059}{arXiv:2403.13059}},
}

\bib{LZ}{misc}{
      author={Long, Zhouyu},
      author={Zhou, Junbao},
       title={Global rigidity and the {Hessian} energy identity for the
  one-phase {Bernoulli} problem},
        date={2026},
        note={\href{https://arxiv.org/abs/2611.22799}{arXiv:2611.22799}},
}

\bib{OpenAI}{misc}{
      author={{OpenAI}},
       title={The critical dimension for one-phase {Bernoulli} minimizers},
        date={2026},
  note={\href{https://github.com/openai/math/tree/main/preprints/The-critical-dimension-for-one-phase-Bernoulli-minimizers-September-24-2026}{Preprint
  of September~24},
  \href{https://openai.com/index/sharing-ai-progress-in-mathematics/}{released
  October~6}},
}

\bib{Simons}{article}{
      author={Simons, James},
       title={Minimal varieties in {Riemannian} manifolds},
        date={1968},
     journal={Ann. of Math. (2)},
      volume={88},
      number={1},
       pages={62\ndash 105},
}

\bib{Velichkov}{book}{
      author={Velichkov, Bozhidar},
       title={Regularity of the one-phase free boundaries},
      series={Lecture Notes of the Unione Matematica Italiana},
   publisher={Springer},
     address={Cham},
        date={2023},
      volume={28},
}

\bib{Weiss}{article}{
      author={Weiss, Georg~S.},
       title={Partial regularity for a minimum problem with free boundary},
        date={1999},
     journal={J. Geom. Anal.},
      volume={9},
      number={2},
       pages={317\ndash 326},
}

\bib{YZ}{misc}{
      author={Yan, Zetian},
      author={Zhu, Xingyu},
       title={Nonnegative {Ricci} curvature and uniformly convex boundary
  forces compactness},
        date={2026},
        note={\href{https://arxiv.org/abs/2605.31477}{arXiv:2605.31477}},
}

\end{biblist}
\end{bibdiv}
